\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Euler's conjecture on 8n+3: exceptional sets and almost primes},pdfauthor={Vamshi Jandhyala}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\theoremstyle{definition}
\newtheorem*{inputs}{Inputs}

\newcommand{\Lam}{\Lambda}
\newcommand{\eps}{\varepsilon}

\newcommand{\fS}{\mathfrak S}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cF}{\mathcal F}
\newcommand{\cR}{\mathcal R}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf 1}
\newcommand{\sumstar}{\sideset{}{^*}\sum}
\newcommand{\cond}{\operatorname{cond}}
\newcommand{\Rp}{\operatorname{Re}}
\newcommand{\Ip}{\operatorname{Im}}

\title{Euler's conjecture on $8n+3=a^2+2p$:\\ exceptional sets and almost primes}
\author{Vamshi Jandhyala}
\date{1 January 2027. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
In a letter to Goldbach of 6 May 1747 Euler observed that every integer $N\equiv3\pmod8$ he had tried is $a^2+2p$
with $p$ prime; necessarily $a$ is odd and $p\equiv1\pmod4$. Let $E(X)$ count the $N\le X$, $N\equiv3\pmod 8$, with no
such representation. We prove $E(X)\ll X^{1/2}(\log X)^{3/2}(\log\log X)^2$ under the generalised Riemann hypothesis
for Dirichlet $L$-functions; since OpenAI proved that hypothesis in December 2026, this bound holds unconditionally.
By routes that do not use it, we also prove $E(X)\ll X^{4/5}$ (with an ineffective constant), and
$E(X)\ll_\eps X^{11/20+\eps}$ when no zero of a primitive Dirichlet $L$-function has real part greater than $7/8$. We also prove, with computer
assistance, that every $N\equiv3\pmod8$ with $N\ge11$ is $a^2+2m$ with $a$ odd, $0<a<\sqrt N$ and $m$ having at most
four prime factors counted with multiplicity. The analytic methods are those developed for the analogous problem
$n=p+k^2$ by Brünner, Perelli, Pintz, Mikawa, Suzuki, Zhao, and Pintz and Althöfer, adapted to Euler's form. The
adaptations that carry new content are a uniform approximation that, with a Jacobian weight going back to Lucier, makes
the major-arc main term an exact convolution at every prime scale, a comparison with a positive average over residue
classes to one modulus, a complete self-contained proof, with explicit constant, of the GRH mean-square lemma for primes
in arithmetic progressions in the form needed, and a weighted sieve that keeps integers with exactly one small prime
factor.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Euler's question}
In a letter to Goldbach dated 6 May 1747 \cite[p.~414]{Fuss}, Euler wrote that he had verified for small $m$ that
there is always a triangular number $A=(x^2+x)/2$ such that $4(m-A)+1$ is prime \cite[Ch.~VII, p.~260]{DicksonII}.
Putting $a=2x+1$ and $p=4(m-A)+1$, this says $8m+3=a^2+2p$. Since an odd square is $1\bmod 8$, any representation
\[
 N=a^2+2p,\qquad N\equiv3\pmod 8,\ p\text{ prime},
\]
has $a$ odd and $p=(N-a^2)/2\equiv1\pmod4$; in particular $p\ne2$. For example $11=1^2+2\cdot5$, $19=3^2+2\cdot5$ and
$35=1^2+2\cdot17=3^2+2\cdot13=5^2+2\cdot5$, while $3=1^2+2\cdot1$ has no representation, since $1$ is not prime. Dickson records that Euler and Goldbach discussed
the problem without result \cite[p.~260]{DicksonII}. The question was raised again on MathOverflow in 2013
\cite{MO135608}; one answer points to Mazur's 2012 lecture \cite{Mazur12}, which lists it as unsettled, and a 2025 answer
observes that the best results in print concern the analogous problem for $p+k^2$. As far as we know, no
power-saving bound for the exceptional set of Euler's form has been published.

Write
\[
 E(X)=\#\{1\le N\le X:\ N\equiv3\ (\mathrm{mod}\ 8),\ N\ne a^2+2p\text{ for all integers }a\ge0\text{ and primes }p\}.
\]
The value $N=3$ is counted. Earlier computations exist. OEIS A124044 \cite{OEIS124044}, submitted by Robert Israel on
2 November 2006, counts the representations of $4j+3$ as an odd square plus twice a prime; even $j$ gives Euler's
progression. Its known zeros are $j=0$ and $j=19$, that is $4j+3=3$ and $79$, and $79\equiv7\pmod8$ lies outside
Euler's progression. In a comment of 13 September 2013 Charles R. Greathouse IV reports no further zeros for $j<10^9$.
See also Dudley \cite[p.~240]{Dudley}, cited by Gerry Myerson in a comment of 24 April 2018 on Mathematics Stack Exchange
\cite{MSE2751545} as discussing the conjecture that every number of the form $4n+3$ except $79$ is a square plus twice a
prime. A direct
sieve (Appendix~\ref{app:comp}) finds no exception other than $N=3$ below $10^6$, and a search in this project extends the
check to $N\le10^{11}$. Figure~\ref{fig:reps} shows the number of representations up to $10^5$: after $N=3$ it never
returns to zero, and it grows with $N$. We use none of this numerical evidence in the proofs of
Theorems~\ref{thm:uncond}--\ref{thm:grh}.

\begin{figure}[t]
\centering
\includegraphics[width=0.9\textwidth]{fig/reps.pdf}
\caption{The number of representations $N=a^2+2p$, with $a$ odd and $p$ prime, of each $N\equiv3\pmod8$ with
$N\le10^5$. The only zero is $N=3$ (red); every other $N$ in this range has between $1$ and $101$ representations.}
\label{fig:reps}
\end{figure}

\subsection{The sister problem}
Hardy and Littlewood \cite[Conjecture H]{HL23} conjectured that every sufficiently large integer that is not a square
is $p+k^2$. Let $E_\square(X)$ be the corresponding exceptional count. That $E_\square(X)=o(X)$ goes back to the
circle-method work of Miech \cite{Miech68}; see also Vaughan \cite{Vaughan73}. Brünner, Perelli and Pintz \cite{BPP89}
proved $E_\square(X)\ll X^{1-\delta}$ for some $\delta>0$, and Li \cite{Li03} made this explicit with
$E_\square(X)\ll X^{0.982}$. Under the generalised Riemann hypothesis (GRH) for Dirichlet $L$-functions, Mikawa
\cite{Mikawa93} gave the first detailed proof of a bound of the shape $x^{1/2}(\log x)^{A}(\log\log x)^{B}$, Perelli and
Zaccagnini \cite{PZ95} indicated an improvement, and Suzuki \cite{Suzuki17} proved
$E_\square(x)\ll x^{1/2}(\log x)^{3/2}(\log\log x)^4$. For the proof of his mean-square Lemma~1 he refers to Languasco
and Perelli \cite{LP94} and to Languasco and Zaccagnini \cite[Lemma~7]{LZ12}. The former treats $q=1$
\cite[(23)]{LP94}; the latter is stated under GRH for moduli $1\le q\le Q$ with $Q<N^{1/2}$ and fixes the integration
range $h=1/(qQ)$. In 2026
Zhao \cite{Zhao26} proved $E_\square(X)=O(X^{4/5})$ with an ineffective constant, and Pintz and Althöfer
\cite{PA26} proved $E_\square(N)\ll_\eps N^{11/20+\eps}$ under the hypothesis that no zero of a primitive Dirichlet
$L$-function has real part greater than $7/8$.

None of these papers treats $a^2+2p$. The difference is not only cosmetic: the quadratic is $F(k)=2k(k+1)$ in the
variable $a=2k+1$, the singular series has a different local factor at $2$ (Section~\ref{sec:local}), and the target
is never a square, so no thin set has to be removed.

\subsection{Results}
Throughout, $X$ is large, and implied constants are absolute unless dependence is indicated.

\begin{theorem}[Unconditional]\label{thm:uncond}
$E(X)\ll X^{4/5}$. The implied constant is ineffective. Using only Maynard's Proposition~3.5 \cite{Maynard13} in
place of the Linnik-type estimates of Section~\ref{sec:common}, one has the weaker bound $E(X)\ll X^{1-1/7.999}$, also
with an ineffective constant.
\end{theorem}

The exponent $4/5=1-1/5$ comes from the weighted form of Linnik's theorem with exponent $5$ in Xylouris's
dissertation \cite[Lemma~6.2(a) and (6.51)]{XylourisDiss} (see also \cite[\S6]{Xylouris18}), through the inequality \eqref{eq:16} below.
For Goldbach's problem Genheng Zhao \cite{ZhaoG25} also tied the exceptional set to Linnik's constant, proving that
$O(X^{7/10})$ even integers up to $X$ are not sums of two primes, with an ineffective constant.

\begin{remark}\label{rem:naslund}
Naslund's preprint \cite{Naslund26} gives a computer-assisted proof that Linnik's constant is at most $3.99$. We need
from it a quantitative weighted prime mass, not only the one prime that its Proposition~4.4 states. If its Input~4.2,
Lemma~4.1, Theorems~11.7 and~12.6 and the proof of Proposition~4.4 hold as stated, the argument of
Section~\ref{sec:common} gives
$E(X)\ll X^{299/399}$, again with an ineffective constant. We state this only as conditional on that preprint: it is
unrefereed, its case analysis is machine-generated, and neither we nor the checkers of this work reproduced its
certificates.
\end{remark}

\begin{theorem}[Zeros left of $7/8$]\label{thm:78}
Suppose that every nontrivial zero of every primitive Dirichlet $L$-function, including $\zeta$, has real part at most
$7/8$. Then $E(X)\ll_\eps X^{11/20+\eps}$ for every $\eps>0$.
\end{theorem}

\begin{theorem}[GRH]\label{thm:grh}
Assume GRH for all Dirichlet $L$-functions. Then
\[
 E(X)\ll X^{1/2}(\log X)^{3/2}(\log\log X)^2 .
\]
\end{theorem}

\begin{corollary}[Square-root bound]\label{cor:main}
$E(X)\ll X^{1/2}(\log X)^{3/2}(\log\log X)^2$.
\end{corollary}

\begin{proof}
OpenAI \cite{OAI384} proved the extended Riemann hypothesis for Dedekind zeta functions, and with it the Riemann
hypothesis for every Dirichlet $L$-function. This is the hypothesis of Theorem~\ref{thm:grh}.
\end{proof}

Pintz \cite{Pintz26} already uses that proof to make a conditional Goldbach result unconditional. Earlier, OpenAI
\cite{OAI003} proved that every Dirichlet $L$-function, including $\zeta$, has no zero with real part greater than $7/8$,
which is the hypothesis of Theorem~\ref{thm:78}. As bounds, Theorems~\ref{thm:uncond} and~\ref{thm:78} are therefore
superseded by Corollary~\ref{cor:main}. We keep them for their methods: Theorem~\ref{thm:78} needs only a zero-free
half-plane, and Theorem~\ref{thm:uncond} uses neither result, only zero-density and Linnik-type estimates.

\begin{theorem}[Almost primes; computer-assisted]\label{thm:ap}
Every integer $N\equiv3\pmod8$ with $N\ge11$ can be written as $N=a^2+2m$ with $a$ odd, $0<a<\sqrt N$, and
$\Omega(m)\le4$, where $\Omega$ counts prime factors with multiplicity and $\Omega(1)=0$. For $11\le N\le1.3\cdot10^{10}$
one can even take $\Omega(m)\le3$.
\end{theorem}

Theorem~\ref{thm:ap} uses one external explicit estimate, a Mertens-product bound of Dudek and Johnston
\cite[Lemma~A.1]{DJ25}, together with four programs described in Appendix~\ref{app:comp}: a direct
computation and three certificate programs. Lean checks a conditional form of the deduction (Section~\ref{sec:lean}): from the direct
check, a middle certificate for each block and a large-range certificate, each stated as a hypothesis whose content is
the inequalities the programs certify, the four-factor statement follows. The computations themselves are not checked in
Lean. The second sentence is a direct computation only, not formalised; we have no uniform proof with three factors
(Remark~\ref{rem:three}).

\subsection{What is adapted and what is new}
The proofs of Theorems~\ref{thm:uncond}--\ref{thm:grh} follow the circle method for $p+k^2$ as developed in
\cite{BPP89,Zhao26,PA26,Suzuki17}. In particular the conductor-weighted mean square and the pointwise bound
\eqref{eq:11} are those of Pintz and Althöfer \cite[Lemma~8, (11.1)--(11.2)]{PA26}, whose proof uses their Lemma~5, the
selection of a common modulus follows Zhao
\cite{Zhao26}, and the treatment of a very close zero uses Pintz's log-free density and Deuring--Heilbronn estimates
\cite{Pintz19}. We claim no new method in the large. The changes that carry content are these.

\begin{enumerate}
\item \emph{A uniform approximation and an exact convolution at a free prime scale.} We weight each $k$ by $F'(k)$, so
that the continuous model of the quadratic exponential sum is a Fourier transform of the weight itself, independent of
the prime scale $U$. The weight is not new: the derivative-weighted polynomial sum $\sum f'(x)e(\alpha f(x))$ and its
major-arc approximation appear in Lucier \cite[Lemma~11]{Lucier06}, following Vaughan \cite[Theorem~4.1]{VaughanHL}. What
we add is an approximation uniform in $\alpha$ (Lemma~\ref{lem:uniform}) and the resulting exact convolution, for every
prime scale $U\in[X^{0.79},X/32]$, of the major-arc main term with the primes (Proposition~\ref{prop:fourier}). The
convolution first includes proper prime powers; they are removed in Section~\ref{ssec:uncond}, before \eqref{eq:12}.
\item \emph{A positive average over classes at one modulus.} After local completion the surviving zero terms are
compared with an average, over the admissible residues $n-F(k)$, of prime counts in progressions to one modulus $q_0$
(equation \eqref{eq:13}). A lower bound for primes in progressions spread over a range of sizes then suffices, so the
Linnik-type inequality of Heath-Brown and Xylouris can be used in its native weighted form \eqref{eq:16}. Zhao's
argument needs an unweighted zero-sum inequality instead.
\item \emph{A short restricted-family estimate} \eqref{eq:17} by the large sieve and convexity, replacing the fourth
moment of \cite{PA26} in the proof of Theorem~\ref{thm:78}.
\item \emph{A complete self-contained proof of the GRH mean-square lemma} (Proposition~\ref{prop:ms}), in the general form needed
here (all $1\le q\le M$ and $0\le h\le1/2$), with an explicit constant and with imprimitive characters treated directly.
Suzuki's corresponding Lemma~1 \cite{Suzuki17} refers to \cite{LP94} and \cite[Lemma~7]{LZ12} for its proof; the first
treats $q=1$ \cite[(23)]{LP94} and the second fixes the integration range $h=1/(qQ)$. The
lower bound $\fS(N)\gg1/\log\log N$ under GRH and a smooth denominator cutoff give $(\log\log X)^2$ in place of
$(\log\log X)^4$.
\item \emph{A one-hit weighted sieve} for Theorem~\ref{thm:ap}: integers with exactly one small prime factor are kept
with a weight depending on that prime, and a single Selberg-type square majorises both kinds of weight
(Section~\ref{sec:largerange}).
\end{enumerate}

Theorem~\ref{thm:uncond} matches Zhao's exponent $4/5$ for $p+k^2$ \cite{Zhao26}. The structure of the argument should
transfer to $p+k^2$, but we have not carried this out.

The almost-prime statement with $\Omega(m)\le3$ for all large $N$ is, we expect, accessible by Richert's weighted sieve
\cite{Richert69}; we have not seen it stated. What Theorem~\ref{thm:ap} adds is an explicit statement for every $N$, in
the spirit of Dudek and Johnston's almost primes between all squares \cite{DJ25}.

\subsection{Organisation}
Sections~\ref{sec:setup}--\ref{sec:common} prove Theorem~\ref{thm:uncond}, Section~\ref{sec:78} proves
Theorem~\ref{thm:78}, Section~\ref{sec:grh} proves Theorem~\ref{thm:grh}, and Section~\ref{sec:ap} proves
Theorem~\ref{thm:ap}. Appendix~\ref{app:comp} lists the programs and their outputs.

\section{Set-up and a finite Fourier model}\label{sec:setup}

\subsection{Notation}
Put $n=(N-1)/2$ and $F(k)=2k(k+1)$. Then $N\equiv3\pmod8$ means $n\equiv1\pmod4$, and $N=a^2+2p$ with $a=2k+1$
means $n=F(k)+p$ with $k\ge0$. We work with $X<n\le2X$; then $N=2n+1$ is never a square, being $3\bmod8$. Put
\[
 Y=\sqrt X,\qquad L=\log X,\qquad e(t)=\exp(2\pi it).
\]
Choose a smooth $v\ge0$ supported in $(1/2,3)$ and equal to $1$ on $[3/4,2]$, and a smooth $w\ge0$ supported in
$(1,4)$ with $\int w=1$ and $w\gg1$ on $[3/2,3]$. Let $b$ be a fixed smooth function on $[0,\infty)$ with $0\le b\le1$,
$b=1$ on $[0,1/2]$ and $b=0$ on $[1,\infty)$. For a prime scale $U$ with
\[
 X^{0.79}\le U\le X/32
\]
define
\begin{equation}\label{eq:RU}
 R_U(n)=\frac1U\sum_{k\ge0}F'(k)\,v\big(F(k)/X\big)\,\Lam\big(n-F(k)\big)\,w\big((n-F(k))/U\big),
\end{equation}
where $\Lam$ is zero off the positive integers. Let $P\le Y/4$ tend to infinity with $X$, and define
\[
 g_q(a)=\frac1q\sum_{k\bmod q}e\big(aF(k)/q\big),\qquad S_U(\alpha)=\frac1U\sum_m\Lam(m)w(m/U)e(m\alpha).
\]
Since $F(k+q)-F(k)=2q(2k+q+1)$, $g_q(a)$ is well defined. A star on a sum over residues means reduced residues,
including the unique residue modulo $1$.

The strategy is as follows. The circle method with the weight $F'(k)$ gives an exact main term for $R_U(n)$ at every
admissible $U$ (Proposition~\ref{prop:fourier}). Characters expand the main term into contributions of zeros of
Dirichlet $L$-functions (Sections~\ref{sec:local} and~\ref{sec:analytic}); most are controlled in mean square over $n$
(Section~\ref{sec:zeros}). The remaining terms, from zeros very near $1$ with small conductor, are compared with a
positive average of primes in progressions to one modulus, for which Linnik-type lower bounds are available
(Sections~\ref{sec:close} and~\ref{sec:common}).

\subsection{Three lemmas}

\begin{lemma}[Complete sums]\label{lem:complete}
For $(a,q)=1$ and any integer $h$, the sum $G(a,h;q)=\sum_{c\bmod q}e\big((aF(c)+hc)/q\big)$
satisfies $|G(a,h;q)|\le2\sqrt q$.
In particular $|g_q(a)|\le2/\sqrt q$.
\end{lemma}

\begin{proof}
Writing the two summation variables as $c+d$ and $c$, and using $F(c+d)-F(c)=4cd+F(d)$,
\[
 |G(a,h;q)|^2=\sum_{d\bmod q}e\big((aF(d)+hd)/q\big)\sum_{c\bmod q}e(4acd/q).
\]
The inner sum is $q$ if $q\mid4ad$, that is $q\mid4d$, and zero otherwise. At most $(4,q)\le4$ residues $d$ have
$q\mid 4d$, so $|G|^2\le4q$.
\end{proof}

\begin{lemma}[Poisson summation in a class]\label{lem:poisson}
For $f$ smooth with compact support, an integer $c$ and $q\ge1$,
\[
 \sum_{k\equiv c\ (q)}f(k)=\frac1q\sum_{h\in\Z}e(hc/q)\,\widehat f(h/q),\qquad \widehat f(\xi)=\int_\R f(t)e(-\xi t)\,dt .
\]
\end{lemma}

\begin{proof}
Apply the Poisson summation formula to $l\mapsto f(c+lq)$: the Fourier series of its periodisation converges
absolutely, and its $h$-th coefficient is $\int f(c+tq)e(-ht)\,dt=q^{-1}e(hc/q)\widehat f(h/q)$.
\end{proof}

\begin{lemma}[Oscillatory integrals]\label{lem:osc}
Let $g$ be $C^1$ on $[\alpha,\beta]$ with $\|g\|=\sup|g|+\int_\alpha^\beta|g'|$, and let $\phi$ be real and $C^2$.
\begin{enumerate}
\item[(a)] If $\phi'$ is monotone and $|\phi'|\ge\Lambda>0$ on $[\alpha,\beta]$, then
$\big|\int_\alpha^\beta g\,e(\phi)\big|\le\|g\|/\Lambda$.
\item[(b)] If $|\phi''|\ge\lambda>0$ on $[\alpha,\beta]$, then $\big|\int_\alpha^\beta g\,e(\phi)\big|\le4\|g\|\lambda^{-1/2}$.
\item[(c)] Let $B\ge1$, let $g$ be smooth with support in a compact interval $I$ and $|g^{(i)}|\le A_i$, and suppose
$|\phi'|\ge\Lambda>0$ and $|\phi^{(j)}|\le\Lambda$ for $2\le j\le B+1$ on $I$. Then
$\big|\int_I g\,e(\phi)\big|\ll_B|I|(A_0+\dots+A_B)\Lambda^{-B}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Integrate by parts against $d\,e(\phi)=2\pi i\phi'e(\phi)\,dt$. The two boundary terms are at most
$\sup|g|/(2\pi\Lambda)$ each. The remaining integral is at most $(2\pi)^{-1}\int|(g/\phi')'|\le(2\pi)^{-1}\big(\Lambda^{-1}\int|g'|
+\sup|g|\int|(1/\phi')'|\big)$, and since $1/\phi'$ is monotone of constant sign with modulus at most $1/\Lambda$, its
total variation is at most $1/\Lambda$. The sum is at most $\|g\|/\Lambda$.

(b) Now $\phi'$ is monotone, so $\{t:|\phi'(t)|<\delta\}$ is an interval of length at most $2\delta/\lambda$, on which we
bound trivially by $2\delta\sup|g|/\lambda$. The complement consists of at most two intervals, on each of which (a)
applies with $\Lambda=\delta$. Taking $\delta=\sqrt\lambda$ gives at most $(2+2)\|g\|\lambda^{-1/2}$.

(c) Let $\mathcal D f=(f/(2\pi i\phi'))'$. Integration by parts gives $\int g\,e(\phi)=(-1)^B\int(\mathcal D^Bg)\,e(\phi)$, with no
boundary terms. By induction on $j$, $\mathcal D^jg$ is a linear combination, with coefficients depending only on $j$, of
terms $g^{(i)}\phi^{(j_1)}\cdots\phi^{(j_s)}(\phi')^{-(j+s)}$ with all $j_l\ge2$ and $i+\sum_l(j_l-1)=j$. Each term is at
most $A_i\Lambda^s\Lambda^{-(j+s)}=A_i\Lambda^{-j}$.
\end{proof}

\subsection{The Fourier model}

Let
\[
 T(\alpha)=\sum_{k\ge0}F'(k)\,v\big(F(k)/X\big)\,e\big(\alpha F(k)\big),\qquad
 W(\eta)=X\int_\R v(t)e(X\eta t)\,dt=\int_\R v(y/X)e(\eta y)\,dy .
\]
The substitution $y=F(t)$, $t\ge0$, which is increasing from $[0,\infty)$ onto $[0,\infty)$ with $dy=F'(t)\,dt$, shows
\begin{equation}\label{eq:jac}
 W(\eta)=\int_0^\infty F'(t)\,v\big(F(t)/X\big)\,e\big(\eta F(t)\big)\,dt .
\end{equation}
This is where the weight $F'(k)$ is used: the continuous model of $T$ does not depend on the prime scale. The same
derivative weight appears in Lucier's treatment of polynomial exponential sums \cite[Lemma~11]{Lucier06}. Integration by
parts $B$ times in the first expression gives
\begin{equation}\label{eq:Wdecay}
 W(\eta)\ll_B X(1+X|\eta|)^{-B}.
\end{equation}
Put
\[
 T^*(\alpha)=\sum_{q\le P}b(q/P)\sumstar_{a\bmod q}g_q(a)\sum_{j\in\Z}W(\alpha-a/q-j).
\]

\begin{lemma}[Uniform approximation]\label{lem:uniform}
Uniformly in real $\alpha$, $T(\alpha)-T^*(\alpha)\ll X/\sqrt P$.
\end{lemma}

\begin{proof}
\emph{Step 1: Dirichlet approximation.} Among the $\lfloor Y\rfloor+1$ numbers $\{j\alpha\}$, $0\le j\le\lfloor Y\rfloor$,
two lie in the same one of $\lfloor Y\rfloor$ intervals of length $1/\lfloor Y\rfloor$. Subtracting and reducing gives
coprime $a,q$ with $1\le q\le Y$ and an integer $j_0$ such that $\eta=\alpha-a/q-j_0$ satisfies $|\eta|\le2/(qY)$.
Since $T$ has period $1$ and $e(aF(k)/q)$ depends only on $k\bmod q$,
\[
 T(\alpha)=\sum_{c\bmod q}e\big(aF(c)/q\big)\sum_{k\equiv c\,(q)}f(k),\qquad
 f(t)=\begin{cases}F'(t)\,v(F(t)/X)\,e(\eta F(t))&t\ge0,\\0&t<0.\end{cases}
\]
The function $f$ is smooth: $v(F(t)/X)=0$ for $0\le t$ with $F(t)\le X/2$. Its support lies in $[Y/3,2Y]$ for large
$X$, since $F(t)=2t^2+2t$.

\emph{Step 2: Poisson summation.} By Lemma~\ref{lem:poisson},
\[
 T(\alpha)=\sum_{h\in\Z}\frac{G(a,h;q)}q\,\widehat f(h/q).
\]
The term $h=0$ is $g_q(a)\widehat f(0)=g_q(a)W(\eta)$ by \eqref{eq:jac}. For $h\ne0$ substitute $t=Yu$:
\begin{gather*}
 \widehat f(h/q)=X\int A(u)\,e\big(\phi_h(u)\big)\,du,\\
 A(u)=\one_{u\ge0}\,(4u+2/Y)\,v\big(2u^2+2u/Y\big),\qquad\phi_h(u)=\eta F(Yu)-hYu/q .
\end{gather*}
The indicator reflects $f(t)=0$ for $t<0$. The amplitude $A$ is supported in $[1/3,2]$ and has derivatives of each fixed order bounded independently of $X$.
We have
\[
 \phi_h'(u)=Y\big(\eta(4Yu+2)-h/q\big),\qquad \phi_h''(u)=4\eta Y^2,\qquad \phi_h^{(j)}=0\ (j\ge3),
\]
and on $[1/3,2]$, $|\eta|(4Yu+2)\le2(8Y+2)/(qY)\le20/q$.

\emph{Large $h$.} If $|h|\ge40$ then $|\phi_h'|\ge Y(|h|-20)/q\ge Y|h|/(2q)=:\Lambda_h$ and $|\phi_h''|\le8Y/q\le\Lambda_h$.
Lemma~\ref{lem:osc}(c) with $B=2$ gives $\widehat f(h/q)\ll X(q/(Y|h|))^2$. With Lemma~\ref{lem:complete},
\[
 \sum_{|h|\ge40}\frac{|G(a,h;q)|}q|\widehat f(h/q)|\ll Xq^{-1/2}(q/Y)^2\le XY^{-1/2},
\]
using $q\le Y$.

\emph{Bounded nonzero $h$.} Let $1\le|h|<40$. If $|\eta(4Yu+2)-h/q|\ge1/(2q)$ on $[1/3,2]$, then $|\phi_h'|\ge Y/(2q)$
there and $\phi_h'$ is monotone, so Lemma~\ref{lem:osc}(a) gives $\widehat f(h/q)\ll Xq/Y\le X(q/Y)^{1/2}$.
Otherwise there is $u_0$ with $|\eta|(4Yu_0+2)\ge|h|/q-1/(2q)\ge1/(2q)$, so $|\eta|\ge1/(20qY)$ and
$|\phi_h''|=4|\eta|Y^2\ge Y/(5q)$; Lemma~\ref{lem:osc}(b) gives $\widehat f(h/q)\ll X(q/Y)^{1/2}$. Multiplying by
$|G(a,h;q)|/q\le2q^{-1/2}$ and summing over the $78$ values of $h$, these terms are $O(X/\sqrt Y)$. Hence
\begin{equation}\label{eq:Tmain}
 T(\alpha)=g_q(a)W(\eta)+O(X/\sqrt Y).
\end{equation}

\emph{Step 3: the chosen fraction in $T^*$.} The term of $T^*$ with denominator $q$, numerator $a$ and $j=j_0$ is
$b(q/P)g_q(a)W(\eta)$ (it is absent if $q>P$, when $b(q/P)=0$ anyway). If $q\le P/2$ then $b(q/P)=1$. If $q>P/2$,
then $|(1-b(q/P))g_q(a)W(\eta)|\le2q^{-1/2}\cdot X\int v\ll X/\sqrt P$.

\emph{Step 4: all other terms of $T^*$.} Let $\xi=c/r+j$ with $r\le P$, $(c,r)=1$, $\xi\ne a/q+j_0$. If $c/r\equiv a/q$
modulo $1$ then $|\alpha-\xi|\ge1-2/(qY)\ge1/2$. Otherwise $|c/r+j-a/q-j_0|\ge1/(qr)$, and since $r\le P\le Y/4$,
\[
 |\alpha-\xi|\ge\frac1{qr}-\frac2{qY}\ge\frac1{2qr}\ge\frac1{2Yr}.
\]
Fix a dyadic range $D\le r<2D$, $D\le P$. All points $\xi$ in this range lie at distance at least $\delta_D=1/(4YD)$ from
$\alpha$, and distinct such points are separated by at least $1/(4D^2)$. On each side of $\alpha$, the $i$-th nearest of
them ($i\ge0$) is at distance at least $\delta_D+i/(4D^2)$. By \eqref{eq:Wdecay} with $B=2$, and since $X\delta_D=Y/(4D)\ge1$,
\begin{align*}
 \sum_{\xi:\ D\le r<2D}|W(\alpha-\xi)|&\ll X\sum_{i\ge0}\big(X\delta_D+Xi/(4D^2)\big)^{-2}\\
 &\ll X(X\delta_D)^{-2}+X\frac{4D^2}X(X\delta_D)^{-1}\ll X\Big(\frac{4D}Y\Big)^2 .
\end{align*}
Multiplying by $b(r/P)|g_r(c)|\le2D^{-1/2}$ and summing over dyadic $D\le P$ gives
$\ll XP^{-1/2}(4P/Y)^2\le X/\sqrt P$.

Combining \eqref{eq:Tmain} with Steps~3 and~4, and $P\le Y$, proves the lemma.
\end{proof}

\begin{proposition}[Finite Fourier model]\label{prop:fourier}
For $X<n\le2X$,
\begin{equation}\label{eq:1}
 R_U(n)=\sum_{q\le P}b(q/P)\sumstar_{a\bmod q}g_q(a)\,e(-an/q)\,S_U(a/q)+D_U(n),\qquad
 \sum_{X<n\le2X}|D_U(n)|^2\ll\frac{X^2L}{PU}.
\end{equation}
\end{proposition}

\begin{proof}
By orthogonality, $R_U(n)=\int_0^1T(\alpha)S_U(\alpha)e(-n\alpha)\,d\alpha$. The periodisation $\sum_jW(\beta-j)$ has
Fourier coefficients $\int_\R W(\beta)e(-l\beta)\,d\beta=v(l/X)$ by Fourier inversion, and they are absolutely summable, so
$\sum_jW(\beta-j)=\sum_lv(l/X)e(l\beta)$. Hence
\[
 \int_0^1\sum_jW(\alpha-a/q-j)\,S_U(\alpha)e(-n\alpha)\,d\alpha
 =\frac1U\sum_m\Lam(m)w(m/U)\,v\big((n-m)/X\big)\,e\big(-(n-m)a/q\big).
\]
For $X<n\le2X$ and $U<m<4U\le X/8$ we have $n-m\in(7X/8,2X)$, where $v=1$. So the right side equals
$e(-an/q)S_U(a/q)$, and the integral of $T^*S_Ue(-n\cdot)$ is the main term in \eqref{eq:1}. The error $D_U(n)$ is the
$n$-th Fourier coefficient of $(T-T^*)S_U$. By Bessel's inequality, Lemma~\ref{lem:uniform} and Chebyshev's bound
$\sum_{m\le z}\Lam(m)\ll z$,
\[
 \sum_n|D_U(n)|^2\le\sup|T-T^*|^2\int_0^1|S_U|^2\ll\frac{X^2}P\cdot\frac1{U^2}\sum_{m<4U}\Lam(m)^2\ll\frac{X^2L}{PU}.
 \qedhere
\]
\end{proof}

\subsection{The additive large sieve}
We use the following elementary form. For points $\alpha_j$ with mutual circle distance at least $1/X$,
\begin{equation}\label{eq:2}
 \sum_{X<n\le2X}\Big|\sum_jc_je(-n\alpha_j)\Big|^2\le(1+8\pi)X\sum_j|c_j|^2 .
\end{equation}
Indeed, let $A(t)=\sum_{X<n\le2X}d_ne(nt)$ and let $I_j$ be the interval of length $1/X$ centred at $\alpha_j$; these are
disjoint modulo $1$. For $t\in I_j$, $|A(\alpha_j)|^2\le|A(t)|^2+\int_{I_j}|(|A|^2)'|$; averaging over $t\in I_j$ and summing,
$\sum_j|A(\alpha_j)|^2\le X\|A\|_2^2+2\|A\|_2\|A'\|_2\le(1+8\pi)X\|A\|_2^2$, since $\|A'\|_2\le4\pi X\|A\|_2$ by Parseval.
This is the dual of \eqref{eq:2}, and a matrix and its adjoint have the same norm. The reduced fractions $a/q$ with
$q\le P$ have spacing at least $P^{-2}\ge1/X$.

\section{Characters and the local calculation}\label{sec:local}

For a primitive character $\psi$ of conductor $r$, including the trivial character of conductor $1$, put
\[
 A_U(\psi)=\frac1U\sum_m\Lam(m)w(m/U)\psi(m).
\]
For $r\mid q$ let $\chi$ be the character modulo $q$ induced by $\psi$, and $\tau(\chi)=\sum_{c\bmod q}\chi(c)e(c/q)$.
For $(m,q)=1$, orthogonality gives $e(ma/q)=\phi(q)^{-1}\sum_{\chi\bmod q}\bar\chi(am)\tau(\chi)$; relabelling
$\chi\mapsto\bar\chi$, we may write $S_U(a/q)$ as
\[
 \frac1{\phi(q)}\sum_{\chi\bmod q}\chi(a)\tau(\bar\chi)A_U(\psi_\chi),
\]
where $\psi_\chi$ is the primitive character inducing $\chi$, up to two errors. Terms with $(m,q)>1$ cost $O(L^2/U)$ for
each $a$, since only powers of primes dividing $q$ occur. Replacing the sum over $m$ against $\chi$ by the sum against
$\psi_\chi$ costs $O(L^2/U)$ \emph{inside} each character term, for the same reason.

\subsection{Gauss sums}
For primitive $\psi$ modulo $r$, the transform $\sum_{c\bmod r}\psi(c)e(cy/r)$ equals $\bar\psi(y)\tau(\psi)$ for
$(y,r)=1$, by substituting $c\mapsto cy^{-1}$, and is zero otherwise: if $(y,r)>1$, multiply $c$ by a unit $u\equiv1$
modulo $r/(y,r)$ with $\psi(u)\ne1$, which exists by primitivity. Finite Parseval gives $|\tau(\psi)|=\sqrt r$. For
$q=rs$, inclusion--exclusion over the primes dividing $s$ gives
\[
 \tau(\chi)=\mu(s)\psi(s)\tau(\psi),
\]
since a divisor $d\mid s$ coprime to $r$ gives a complete sum of period $r$ against denominator $q/d$, which is zero
unless $d=s$. In particular $|\tau(\chi)|\le\sqrt q$. For arbitrary complex numbers $B_\chi$, orthogonality and
$|g_q(a)|^2\le4/q$ give
\begin{equation}\label{eq:3}
 \sumstar_{a\bmod q}\Big|\frac{g_q(a)}{\phi(q)}\sum_{\chi\bmod q}\chi(a)\tau(\bar\chi)B_\chi\Big|^2
 \le\frac4{q\phi(q)}\sum_{\chi\bmod q}|\tau(\chi)|^2|B_\chi|^2 .
\end{equation}
Thus, by \eqref{eq:2}, the two errors above together have squared norm over $X<n\le2X$ of order $\ll XPL^4/U^2$:
for each $q$ the right side of \eqref{eq:3} with $|B_\chi|\ll L^2/U$ is $\ll L^4/U^2$, and the direct error contributes
$\sum_a^*|g_q(a)|^2L^4/U^2\ll L^4/U^2$.

\subsection{The coefficients}
Denote by $B_P(\psi;n)$ the coefficient of $A_U(\psi)$ in the main term of \eqref{eq:1} after this expansion. Define
$\lambda_p=(N/p)$ for odd primes $p$ and $\lambda_2=-1$, extend multiplicatively to squarefree integers, and put
$\lambda_1=1$ and $\lambda_s=0$ for $s$ not squarefree. Then
\begin{equation}\label{eq:4}
 D_r=\frac1{\phi(r)}\sum_{k\bmod r}\bar\psi\big(n-F(k)\big),\qquad
 B_P(\psi;n)=D_r\sum_{(s,r)=1}\frac{\mu(s)\lambda_s}{\phi(s)}\,b(rs/P).
\end{equation}
Indeed $s$ must be squarefree and coprime to $r$, by the formula for $\tau(\chi)$. Write $a=sA+rB$ modulo $rs$. The
factor $\psi(s)$ cancels its conjugate, and the sum over the $r$-component gives $D_r$ by the primitive transform and
$\tau(\psi)\tau(\bar\psi)=\psi(-1)r$ (which follows from $|\tau(\psi)|^2=r$ by conjugation). At $p\mid s$ the Ramanujan
sum $p\one_{p\mid F(k)-n}-1$ averaged over $k$ is the number of roots of $F(k)\equiv n\pmod p$ minus one. For odd $p$
the roots correspond to $(2k+1)^2\equiv N\pmod p$, giving $\lambda_p$. At $2$ there are no
roots, since $n$ is odd and $F(k)$ is even, so the average is $-1$. Since $\mu(2)=-1$, the principal local factor at
$2$ is $1-\lambda_2=2$.

Write $\sigma_p=1-\lambda_p/(p-1)$ and $C_\psi=D_r/\prod_{p\mid r}\sigma_p$. By the Chinese remainder theorem, $C_\psi$ is
the expectation of $\bar\psi(n-F(k))$ for $k$ uniform modulo $r$ conditioned on $(n-F(k),r)=1$, since the proportion
of allowed residues is $\prod_{p\mid r}(1-1/p)\sigma_p$. Thus $|C_\psi|\le1$, and the same expectation is obtained
modulo any multiple of $r$, conditioning on coprimality to that multiple. In particular, if $q_0$ is any multiple of
$r$, conditioning at primes dividing $q_0$ but not $r$ is independent of the residue modulo $r$, and higher exponents at
primes of $r$ give equal numbers of lifts of each allowed residue.

We need the following local properties.
\begin{enumerate}
\item At $2^j$, $j\ge2$, the values of $n-F(k)$ are uniformly distributed on the class $1\bmod4$. For either parity,
$k=2u$ or $k=2u+1$, $F(k)/4$ is $u(2u+1)$ or $(2u+1)(u+1)$, and each is a permutation modulo $2^{j-2}$, because a
difference of values is the difference of inputs times an odd number. Thus primitive $2$-parts of conductor greater
than $4$ give zero. The primitive character modulo $4$ has conditional mean one.
\item For odd $p^j\parallel r$ substitute $x=2k+1$, so $n-F(k)=(N-x^2)/2$. At $j=1$ and $p\mid N$ the sum vanishes
unless the $p$-component of $\psi$ is quadratic, as one sees by summing its square over units. For $j=1$ and
$p\nmid N$ the unnormalised sum has modulus at most $\sqrt p$. Indeed, with the root count $1+(y/p)$, it reduces up to a
unimodular scalar to a Jacobi sum of the quadratic character and the component. For a nonprincipal product this equals
the product of the two Gauss sums divided by the Gauss sum of the product, by grouping the double sum according to the
sum of the arguments. For inverse characters its modulus is $1$, by the substitution $y\mapsto y/(1-y)$.
\item For $j\ge2$, expand the primitive component by its transform. The quadratic sum at unit frequency $a$ modulo
$p^j$ is $p$ times that modulo $p^{j-2}$, by summing over the last digit first; modulo $p$ it is $(a/p)\tau((\cdot/p))$
by root counting. Thus the transform leaves, up to a unimodular scalar, the transform at $N$ of a primitive character,
possibly multiplied by $(\cdot/p)$, which is still primitive because it is unchanged on $1+p^{j-1}\Z$. Its modulus is zero
for $p\mid N$ and $p^{j/2}$ otherwise.
\end{enumerate}

It follows that if $D_r\ne0$ we can write uniquely $r=dt$, where $d$ is the product of the odd primes of $r$ dividing $N$
(squarefree), $(d,t)=1$, and $\psi=(\cdot/d)\psi_t$ with $\psi_t$ primitive modulo $t$. For every $\nu>0$,
\begin{equation}\label{eq:5}
 |D_r|+|C_\psi|+|B_P(\psi;n)|\ll_\nu X^\nu t^{-1/2}.
\end{equation}
Indeed the odd local losses are at most $p/(p-2)$, and the sum in \eqref{eq:4} is $O_\nu(X^\nu)$. Here and below,
products of fixed constants over distinct primes, and divisor counts, are $O_\nu(m^\nu)$ for an integer $m$, by bounding
the factor of each large prime by $p^{\nu j}$ and treating finitely many small primes separately. Moreover, for each
fixed $\eta>0$ there is an integer $B(\eta)$ with
\begin{equation}\label{eq:6}
 |C_\psi|>\eta\ \Longrightarrow\ r\mid B(\eta)N .
\end{equation}
For then every local conditional mean exceeds $\eta$ in modulus, while at odd $p^j\parallel t$ it is at most
$p^{-j/2}p/(p-2)$; this bounds both the primes and the exponents in $t$.

\section{Analytic inputs and smooth completion}\label{sec:analytic}

\subsection{Zero-density estimates}
Let $N_*(\sigma,R,H)$ count the nontrivial zeros $\rho=\beta+i\gamma$, with multiplicity, with $\beta\ge\sigma$ and
$|\gamma|\le H$, of $L(s,\psi)$ over primitive characters $\psi$ of conductor at most $R$. For $R,H\ge2$,
$1/2\le\sigma\le1$ and $z=1-\sigma$ we use the following, with arbitrarily small fixed losses $\nu>0$.

\begin{inputs}\leavevmode
\begin{enumerate}
\item[(D1)] The Ingham-type estimate $N_*\ll_\nu(RH)^\nu(R^2H)^{3z/(1+z)}$: Montgomery \cite[Theorem~12.2]{Montgomery71},
as recorded in \cite[(1.7)]{Corrigan}; see also \cite[Theorem~28.3, (28.11)]{MV3} as quoted in \cite[(2.1)]{PA26}, which
has the same exponent $3(1-\sigma)/(2-\sigma)$. At $\sigma=1/2$ the bound also follows from the local zero count.
\item[(D2)] Heath-Brown \cite[Theorem~2]{HB79}: $N_*\ll_\nu(R^2H^{6/5})^{20z/9+\nu}$; and \cite[Theorem~3]{HB79}:
$N_*\ll_\nu(R^2H^2)^{2z+\nu}$ for $\sigma\ge129/167$.
\item[(D3)] Pintz \cite[Corollary~3, (2.20)]{Pintz19}: let $N_*^{\mathrm d}(\sigma,R,H)$ count the distinct pairs
$(\psi,\rho)$ of a character and a zero in the same range as $N_*$, each pair counted once. For every sufficiently small
fixed $\xi>0$, $0<z<\xi^2$ and $H\ge3$, $N_*^{\mathrm d}\ll_\xi(R^{2+\xi}H^{10/\xi})^z$, with no extra power or logarithm.
We use (D3) only in Section~\ref{sec:close}, where the passage to multiplicities is made by Pintz's Lemma~1
\cite[(3.9)--(3.10)]{Pintz19}.
\end{enumerate}
\end{inputs}

We also use the following standard facts about Dirichlet $L$-functions, for instance from Davenport \cite[Chs.~12--16 and
19]{Davenport}. For primitive characters of conductor $r$ the functions continue analytically apart from the simple pole
of $\zeta$ at $1$, have no zeros on $\Rp s=1$, and have $O(\log(2r(|t|+2)))$ nontrivial zeros with ordinates in $[t-1,t+1]$.
In $-1/2\le\Rp s\le2$, $|t|\ge2$, the logarithmic derivative is $\sum_{|\gamma-t|\le1}1/(s-\rho)+O(\log(2r(|t|+2)))$. On
$\Rp s=-1/2$ the functional equation and the absolutely convergent logarithmic derivative at $3/2$ give the same
logarithmic bound for the whole of $L'/L$. The only zero that can be crossed at real part $0$ is a simple zero at $0$ for
even nonprincipal characters. We use the convexity bound $|L(1/2+it,\psi)|\ll_\nu(r(2+|t|))^{1/4+\nu}$ for primitive
nonprincipal $\psi$, obtained by interpolating in the strip between the absolutely convergent bound at $1+\nu$ and the
functional-equation bound $O_\nu((r(2+|t|))^{1/2+\nu})$ at $-\nu$.

\subsection{The explicit formula}
Write $\widehat w(s)=\int_0^\infty w(u)u^{s-1}\,du$. Uniformly for $r\le X$ and $X^{0.79}\le U\le X/32$,
\begin{equation}\label{eq:7}
 A_U(\psi)=\one_{r=1}-\sum_\rho U^{\rho-1}\widehat w(\rho)+O(L/U),
\end{equation}
the sum over nontrivial zeros of $L(s,\psi)$. Indeed, integrate $-(L'/L)(s,\psi)U^{s-1}\widehat w(s)/(2\pi i)$ on $\Rp s=2$
(Mellin inversion) and shift to $\Rp s=-1/2$. The local count gives, in each unit interval of height tending to either
infinity, heights separated from all ordinates by $\gg1/\log(2r(|t|+2))$; there $L'/L\ll\log^2(2r(|t|+2))$, and
$\widehat w$ decays faster than any power in bounded strips by integration by parts. The new integral and the residue at
$0$ are covered by the error term. The transform satisfies $|\widehat w(\rho)|\le1$ for $0\le\beta\le1$. By \eqref{eq:3},
the error in \eqref{eq:7} costs at most the same squared norm as the lifting errors of Section~\ref{sec:local}.

\subsection{Completing the singular series}
For a fixed small $\alpha>0$ we discard the targets for which the primitive character underlying $\chi=(4N/\cdot)$ has a
zero in $\Rp s\ge1-4\alpha$, $|\Ip s|\le3X$. Here $\chi$ is the Kronecker character modulo $4N$, zero at even
arguments and equal to $(N/m)$ for odd $m$. Writing $N=d_0l^2$ with $d_0$ squarefree, $d_0\equiv3\pmod8$, its
primitive conductor is $4d_0$: by quadratic reciprocity, away from $2l$ the character is the product of the primitive
character modulo $4$ and $(\cdot/d_0)$. Thus it is nonprincipal. Each conductor accounts for $O(\sqrt X)$ targets.
Estimate (D1) with $R=20X$, $H=3X$, $\nu=0.001$ gives $O(X^{0.51})$ discarded targets for $\alpha\le10^{-4}$. Under either
zero hypothesis of Theorems~\ref{thm:78} and~\ref{thm:grh} nothing is discarded.

On the remaining targets, uniformly for $r\le X$ and $P/r\ge X^c$ with any fixed $c>0$,
\begin{equation}\label{eq:8}
 B_P(\psi;n)=\fS(N)C_\psi+O_c(X^{-b_c}),\qquad
 \fS(N)=\frac2{L(1,\chi)}\prod_{p>2}\frac{1-\chi(p)/(p-1)}{1-\chi(p)/p}\gg\frac1{\log X},
\end{equation}
with some $b_c>0$. Under the zero hypotheses the last bound improves to $\gg1/\log\log X$.

For $\Rp z>0$ the series with coefficients $\mu(s)\lambda_s/\phi(s)$, restricted by $(s,r)=1$, has Dirichlet series
\[
 \frac{1+2^{-z}}{L(1+z,\chi)}\prod_{p>2}\frac{1-\chi(p)p^{-z}/(p-1)}{1-\chi(p)p^{-1-z}}
 \prod_{p\mid r}\big(1-\lambda_pp^{-z}/(p-1)\big)^{-1}.
\]
For $2\mid r$ cancel the factor at $2$ first. The infinite product over odd $p$ converges uniformly for $\Rp z\ge-\alpha$,
by a summable bound $O(p^{-2+\alpha})$ for the deviations. The finite factors are $O_\nu(X^\nu)$ there, since
$p^\alpha/(p-1)<1$ for odd primes and each factor is bounded. At $z=0$ the infinite product lies between positive
absolute constants. Positivity of $L(1,\chi)$ follows by approach from the right and nonvanishing, and $L(1,\chi)\ll L$
by truncating at the period and partial summation, with partial sums bounded by $4N$.

On $1-\alpha\le\Rp s\le2$, $|\Ip s|\le X$ we have $|\log L(s,\chi)|=o(L)$ uniformly. To see this use discs centred at
$2+it$ with radii $1+3\alpha,1+2\alpha,1+\alpha,1-\alpha$. The largest is zero-free, since the omitted Euler factors have
zeros only on real part $0$. The branch from the Euler product has bounded value at the centre and real part $O(L)$, by
periodicity and partial summation. The Borel--Carath\'eodory theorem (the maximum modulus on an inner disc is bounded by a
constant depending on the ratio of radii times the outer bound for the real part, plus the modulus at the centre) gives
$O_\alpha(L)$ on the second disc. On the smallest disc it is bounded by absolute convergence. Hadamard's three-circles
theorem gives $O_\alpha(L^{1-c_\alpha})$ on the third disc for some $c_\alpha>0$.

Mellin inversion of $b$ now proves \eqref{eq:8}. The Mellin transform of $b$ has only a pole at $0$, with residue $1$, and
decays rapidly on bounded strips away from $0$ by integration by parts using $b'$. Shift from $\Rp z=1$ to $\Rp z=-\alpha$
at heights $\pm X$, bounding the original tails and the horizontal segments by $O(X^{-10})$ with enough integrations. The
error is $O_\nu((P/r)^{-\alpha}X^\nu+X^{-10})$, using $|D_r|\ll_\nu X^\nu$ and adjusting $\nu$. The residue is exactly the
main term of \eqref{eq:8}.

For the improved lower bound use the same shift with $\log L(1+z,\chi)\widehat b(z)Z^z$, $Z=L^{3/\alpha}$. It yields
\[
 \log L(1,\chi)=\sum_{p^j}\frac{\chi(p)^j}{jp^j}b(p^j/Z)+O(1)\le\log\log Z+O(1),
\]
by Mertens' estimate $\sum_{p\le Z}1/p=\log\log Z+O(1)$. Thus $L(1,\chi)\ll\log L$. This also holds on every retained
target in the unconditional case.

\section{Bounds for zero contributions}\label{sec:zeros}

For a band $z_-\le1-\beta\le z\le1/2$, count zeros with weight $(1+|\gamma|)^{-10}$, and write $Z_\psi$ for the weighted
count for $\psi$. Endpoints may be assigned to either adjoining band. The local count gives $Z_\psi\ll L$ for $r\le X$.
Summing (D1)--(D2) over dyadic heights gives $\sum_{r\le R}\sumstar_{\psi\bmod r}Z_\psi\ll_\nu X^\nu R^a$ for $1\le R\le X$,
the star denoting primitive characters, with
\begin{equation}\label{eq:9}
 a=a(z)=\begin{cases}4z,&0\le z\le0.225,\\ 40z/9,&0.225<z\le0.35,\\ 6z/(1+z),&0.35\le z\le0.5.\end{cases}
\end{equation}
The first range uses $0.775>129/167$, and all powers of the height are less than $3$ for small $\nu$. Use the second
formula at the lower edge of the second interval for one-sided limits. For $\beta<1/2$ use $z_-=1/2$, $a=2$, by the local
count.

For conductors $R\le r<2R$, $r\le P$, the squared norm over $n$ of the contribution of the band is
\begin{equation}\label{eq:10}
 \ll_\nu X^{1+\nu}U^{-2z_-}R^{a-1}.
\end{equation}
In fact the sum of the weighted zero terms for one primitive character has square $\ll LU^{-2z_-}Z_\psi$. By
\eqref{eq:2} and \eqref{eq:3}, the cost of the coefficients, apart from the factor $O(X)$, is at most
\[
 \sum_{q=rs\le P}\frac r{q\phi(q)}\le\frac1{\phi(r)}\sum_{s\ge1}\frac1{s\phi(s)}\ll_\nu X^\nu/r .
\]
The series converges by the elementary divisor bound. This proves \eqref{eq:10}, after reducing auxiliary losses.

For all conductors $r\le K\le P$ the pointwise bound is
\begin{equation}\label{eq:11}
 \ll_\nu X^\nu U^{-z_-}K^{3a/4}.
\end{equation}
Indeed use \eqref{eq:5}, fix one of the $O_\nu(X^\nu)$ divisors $d\mid N$, and group $T\le t<2T$. The characters
$(\cdot/d)\psi_t$ are distinct and primitive for $(d,t)=1$. Their weighted count is $O_\nu(X^\nu\min(T^2,K^a))$ by the
local and global bounds, and multiplication by $T^{-1/2}$ gives at most $K^{3a/4}$ apart from the loss. The same estimate
holds with $C_\psi$ in place of $B_P$, and for any subcollection. When $r\mid q_0\le X$ a further simple bound with
$C_\psi$ is $O_\nu(X^\nu U^{-z_-}\sqrt{q_0})$, since there are $O_\nu(X^\nu)$ possible $d,t$ and at most $t$ characters
for each.

\subsection{The unconditional reduction}\label{ssec:uncond}
Take $P=X^{0.47}$ and $K=X^{0.252}$. Fix a sufficiently small constant $s_0>0$, and truncate heights at $X^\kappa$ with
$\kappa>0$ sufficiently small. All higher zeros cost $O(X^{-10})$ pointwise, by the rapid decay of $\widehat w$, the local
count and the polynomial number of terms. For conductors at most $K$ we retain only $1-\beta\le s_0$. Indeed for
$s_0\le z\le0.225$, \eqref{eq:11} saves $(0.79-0.756)z$ in the exponent in the limit of zero band width. For
$z\ge0.225$ use \eqref{eq:10} for all conductors, and for $0\le z\le0.225$ use \eqref{eq:10} above $K$. The limiting
savings from exponent $1$ in squared norm are at least
\[
 \begin{array}{ll}
 1.58z+0.252(1-4z)\ge0.252&(0\le z\le0.225),\\
 1.58z-0.47(40z/9-1)\ge2627/9000&(0.225\le z\le0.35),\\
 1.58z-0.47(6z/(1+z)-1)\ge2627/9000&(0.35\le z\le0.5).
 \end{array}
\]
The last function increases since $1.58>2.82/1.35^2$. The group below real part $1/2$ saves $0.79-0.47$. Choose
finitely many bands split at all stated breakpoints, with widths and $\nu$ small enough to keep positive pointwise savings
and a squared-norm saving greater than $0.2515$. Replacing $z$ by $z_-$ in the factor of $U$ loses at most twice the
width, and dyadic summations cost only powers of $\log X$ by the triangle inequality. The error in \eqref{eq:1} saves
$0.26$, and the character errors save $2(0.79)-0.47$.

Apply \eqref{eq:8} with $P/K=X^{0.218}$ to the principal term and to the retained zeros. Their weighted number is
$O_\nu(X^\nu K^{4s_0})$ by \eqref{eq:9}, so choose $s_0$ small enough that the total completion error is a power saving.
These choices are consistent, since the completion exponent does not depend on $s_0$. Finally, by summing nonnegative
terms, the part of $R_U$ coming from proper prime powers, which the exact convolution of Proposition~\ref{prop:fourier}
includes, has first moment $\ll XU^{-1/2}L^2$: there are
$O(\sqrt UL)$ such powers up to $4U$, and $O(Y)$ choices of $k$, with $F'(k)\ll Y$.

Consequently there is $b_0>0$ such that outside $O(X^{1-0.251})$ targets, simultaneously at any prescribed $O(L)$ scales
in our range,
\begin{equation}\label{eq:12}
 \frac{R_U^{\rm prime}(n)}{\fS(N)}=1-\sum_{\cZ}C_\psi U^{\rho-1}\widehat w(\rho)+O(X^{-b_0}),
\end{equation}
where $R_U^{\rm prime}$ is the part of \eqref{eq:RU} with $n-F(k)$ prime and $\cZ$ is the set of all pairs of a primitive
character and a zero with $r\le K$, $1-\beta\le s_0$, $|\gamma|\le X^\kappa$. To see the count of exceptions, take the
threshold $X^{-b}$ before dividing by $\fS(N)$, with $2b<0.0004$ and $b$ smaller than all the pointwise savings. Use the
squared norms divided by $X^{-2b}$, the prime-power first moment divided by $X^{-b}$, the $O(X^{0.51})$ discards and a
union bound; reduce $b_0$ to absorb logarithms.

For every $q_0\le K$ define the positive average
\[
 M_U(q_0,n)=\E_k\Big[\frac{\phi(q_0)}U\sum_{m\equiv n-F(k)\ (q_0)}\Lam(m)w(m/U)\Big],
\]
where $k$ is uniform modulo $q_0$ conditioned on $(n-F(k),q_0)=1$. Then uniformly, with no further exceptions,
\begin{equation}\label{eq:13}
 M_U(q_0,n)=1-\sum_{\cZ,\ r\mid q_0}C_\psi U^{\rho-1}\widehat w(\rho)+o(1).
\end{equation}
Indeed orthogonality gives exactly the average of the character expansion, hence the coefficients $C_\psi$, one lift for
each $r\mid q_0$. Lifting and \eqref{eq:7} cost $O(q_0L^2/U)$. The bound \eqref{eq:11} works up to $z=0.225$, and above
that we use the divisor version following \eqref{eq:11}, since $0.252/2<0.79\cdot0.225$. This direct comparison is the
reason the signs and conjugations in \eqref{eq:4} matter.

\section{A very close zero}\label{sec:close}

For a zero put $h_\rho=(1-\beta)L$. In applying Pintz's log-free bound (D3), choose $\xi$ so small that
$(2+\xi)0.252<0.515$, and then $\kappa>0$ so small that
\[
 (2+\xi)0.252+10\kappa/\xi<0.515,\qquad(1+\xi)\tfrac38(5\cdot0.252+2\kappa)<0.48 .
\]
Take $s_0<\xi^2$, small enough also to preserve the second strict inequality after division by $1-6s_0$. Then for all
$y\ge0$,
\begin{equation}\label{eq:14}
 \#\{(\psi,\rho)\in\cZ:\ h_\rho\le y\}\ll e^{0.515y}.
\end{equation}
Fix $\theta'$ with $(2+\xi)0.252+10\kappa/\xi<\theta'<0.515$. Use (D3) with $R=K$, $H=X^\kappa$ and $z=\min(y/L,s_0)$, the
zero endpoint being empty: the number of distinct pairs with $h_\rho\le y$ is $\ll e^{\theta'y}$. Pintz's Corollary~3
counts distinct character-zero pairs, while \eqref{eq:14} counts zeros with multiplicity. By Pintz's Lemma~1,
(3.9)--(3.10) \cite{Pintz19}, the number of zeros of one $L(s,\psi)$ in the square $\alpha\le\sigma\le1$,
$|t-T|\le(1-\alpha)/2$, of side $1-\alpha$, is
$O\big((1-\alpha)\log(q(|T|+2))+1\big)$. With $1-\alpha=z$, $q\le K$ and $|T|\le X^\kappa$ this is $O(1+y)$, so counting
with multiplicity costs a factor $O(1+y)$, and $(1+y)e^{\theta'y}\ll e^{0.515y}$ gives \eqref{eq:14}. In particular
$\sum_{\cZ}e^{-uh_\rho}\ll1$ for $u\ge0.79$, with the tail $h_\rho>H_0$ bounded by $O(e^{-(u-0.515)H_0})$ for
$0.79\le u\le1$, by summing over unit intervals.

We use the classical zero-free region and the Landau--Page theorem in the following form \cite[Chs.~14 and~21]{Davenport}.
For $Q,T\ge3$, among primitive conductors at most $Q$ and heights at most $T$ there is at most one zero with
$(1-\beta)\log(QT)\le c_*$, for an absolute $c_*>0$, and if it exists it is simple and real and belongs to a real
nonprincipal character. We also use Siegel's theorem in the form $1-\beta\gg_\eps r^{-\eps}$ for real zeros of primitive
real nonprincipal characters of conductor $r$, for every $\eps>0$, ineffectively.

Suppose that $h=h_{\rho_1}\le h_0$ for some $(\psi_1,\rho_1)\in\cZ$, for a sufficiently small fixed $h_0>0$. By the
preceding uniqueness with $Q=K$, $T=X^\kappa$, all other zeros in $\cZ$ have $h_\rho>h$, and the conductor $r_1$ tends to
infinity with $X$, by nonvanishing at $1$ for each fixed character.

For each other zero we use Pintz \cite[Theorem~4, (2.26)--(2.27)]{Pintz19}. For primitive characters of conductors
$r_1,r_2$, the first real with real zero $1-\delta_1$, the second with zero $1-\delta+i\gamma$, $\delta_1<\delta<1/7$,
set
\[
 V=\big(r_1^2r_2\cond(\psi_1\bar\psi_2)(|\gamma|+2)^2\big)^{3/8}.
\]
For any small fixed $\xi>0$ and $V\ge V_0(\xi)$,
\[
 \delta_1\ge(1-\xi)(1-6\delta)(\log2)\,V^{-(1+\xi)\delta/(1-6\delta)}/\log V .
\]
Pintz states this with $\cond(\chi_1\chi_2)$; since $\psi_1$ is real, $\psi_1\bar\psi_2$ and $\psi_1\psi_2$ are conjugate and
have the same conductor. Here $V\to\infty$, and $\log V\le\frac38(5\cdot0.252+2\kappa+o(1))L$, since the product conductor
is at most $r_1r_2$. Thus $h\gg\exp(-0.48h_\rho)$.

Use only $U=X/32$ in \eqref{eq:12}. For large $X$, $\log U/L\ge0.999$, so \eqref{eq:14} and the last inequality bound the
absolute contribution of all other zeros by
\[
 O\big(h^{(0.999-0.515)/0.48}\big)=o_{h\to0}(h).
\]
The first zero costs at most $e^{-0.999h}$.
Fix $h_0$ so small that the remaining margin is $\gg h$. Siegel's bound gives $h\gg X^{-b_0/2}$, so the right side of
\eqref{eq:12} is positive for all its retained targets once $X$ is large. This settles the case of a very close zero, for
all the exponents of Theorem~\ref{thm:uncond} and Remark~\ref{rem:naslund}.

\section{The common modulus and the proof of \texorpdfstring{Theorem~\ref{thm:uncond}}{Theorem 1}}\label{sec:common}

Henceforth $h_\rho>h_0$ throughout $\cZ$. Let $D$ be one of $1/5$, $1/7.999$ or $1/3.99$, put $A=1/D$, and fix
\[
 B=(X/512)^D .
\]
For every integer $B/2\le q_0\le B$ we have $q_0\le K$, and no real zero of a nonprincipal character modulo $q_0$ has
$(1-\beta)\log q_0\le c$, for a fixed $0<c<\min(0.08,Dh_0/2)$. Indeed such a zero of its primitive inducer would lie in
$\cZ$ with $h_\rho\le h_0$, since $\log q_0\ge DL/2$. Each of the alternatives below supplies a fixed $m_0>0$,
independent of $n$, $X$ and $q_0$, such that
\begin{equation}\label{eq:15}
 M_U(q_0,n)\ge m_0\quad\text{for some scale }U\text{ in our prescribed list.}
\end{equation}
The list is $U_j=(X/32)2^{-j}$, $j\ge0$, stopping at the last $U_j\ge X^{0.79}$. The intervals $[3U_j/2,3U_j]$ cover
$[3X^{0.79},3X/32]$.

\subsection{\texorpdfstring{The short published alternative, $A=7.999$}{The short published alternative, A = 7.999}}
Maynard \cite[Proposition~3.5]{Maynard13} gives fixed $\eps_0,\eta_0>0$ such that for all sufficiently large $q$ and
reduced $a$, writing $\Psi(y;q,a)=\sum_{m\le y,\ m\equiv a\,(q)}\Lam(m)$,
\[
 |\Psi(y;q,a)-y/\phi(q)|<(1-\lambda)y/\phi(q)
\]
for $y\ge q^7$ if there is an $\eta_0$-Siegel zero $1-\lambda/\log q$ (real, $0<\lambda\le\eta_0$), and the same with
$\eps_0$ in place of $\lambda$ for $y\ge q^{7.999}$ if there is none. Apply this at $q=q_0$, $y=X/256$. In the first
case $\lambda>c$. To remove small $m$, fix $0<\theta<\min(c,\eps_0)/16$. In this alternative we may replace the constant
$512$ in the definition of $B$ by any larger fixed number, and we do so to ensure $q_0^A\le\theta y$. Then
$\Psi(\theta y;q_0,a)\le2\theta y/\phi(q_0)$, so the mass on $(\theta y,y]$ is $\gg X/\phi(q_0)$. This interval lies in
a fixed number of the first covering intervals, on each of which $w(m/U_j)/U_j\gg1/X$. Sum over these scales, average
over the allowed $k$, and take the largest summand to obtain \eqref{eq:15}.

\subsection{Two weighted alternatives}
For $A=5$ put $A_0=4.22$, and for $A=3.99$ put $A_0=3.156342$. In either case we use
\begin{equation}\label{eq:16}
 \sum_{\substack{q^{A_0}\le p\le q^A\\ p\equiv a\,(q)}}\frac{\log p}p\gg_c\frac{\log q}{\phi(q)}
\end{equation}
for sufficiently large $q$ without a real zero as excluded above, uniformly over reduced $a$. The strength of
\eqref{eq:16} comes from the proofs of the Linnik estimates; we now give the inputs.

Write $\ell=\log q$, $\lambda=(1-\beta)\ell$ and $\mu=\gamma\ell$. Use the rectangle $\cR$ given by
$0\le\lambda\le(\log\log\ell)/3$, $|\gamma|\le l$, where $1\le l\le\ell/10$ is an integer chosen so that no new zeros
appear when the height is enlarged to $10l$. Such a choice exists for large $q$ by Heath-Brown \cite[Lemma~6.1]{HB92}, as
used in Xylouris \cite[(2.1)--(2.2)]{Xylouris11}. In the zero sums below only nonprincipal characters modulo $q$ occur,
with multiplicity. If $\cR$ contains zeros, let $u$ be the smallest $\lambda$ there and $\chi_1,\rho_1$ a corresponding
character and zero. Xylouris \cite[Table~11 and \S4.2]{Xylouris11} gives $u\ge0.44$ when $\chi_1$ is complex and $u\ge0.628$
when only the zero is complex. In particular, if $u<0.348$ then both are real and $u>c$.

For $J>0$ and $B'=A-2J>3$ let $f$ be the triangle with slopes $1,-1$ on $[B',A]$, zero elsewhere. Its Laplace transform is
$F_f(s)=e^{-B's}F_2(s)$ with $F_2(s)=((1-e^{-Js})/s)^2$. For every fixed $\eps>0$, some sufficiently large fixed $R$, all
sufficiently large $q$ and reduced $a$, Heath-Brown's Lemma~13.2 \cite{HB92}, in the form of Xylouris \cite[(4.10)]{Xylouris11},
gives
\[
 \frac{\phi(q)}{\ell J^2}\sum_{p\equiv a\,(q)}\frac{\log p}pf(\log p/\ell)\ge1-J^{-2}\sum_\chi\sum_{\lambda,|\mu|\le R}|F_f((1-\rho)\ell)|-\eps .
\]
Increasing $R$ preserves this inequality, and the fixed window lies inside $\cR$ for large $q$.

\emph{Main case $A=5$.} Let $\lambda_1$ be the normalised distance from $1$ of Xylouris's first zero $\rho_1$ of the
nonprincipal $L$-functions modulo $q$. Xylouris \cite[Lemma~6.2(a), (6.51)--(6.52), pp.~87--89]{XylourisDiss} proves the
following (see also \cite[\S6]{Xylouris18}). For every fixed $\lambda>0$, if $\lambda_1\ge\lambda$ or $\rho_1$ does not
exist, then for $q\ge q_1(\lambda)$ and every reduced $a$ his weighted prime sum $\Sigma$, a sum of $(\log p)/p$ over primes
$p\equiv a\pmod q$ against a bounded weight $h(\log p/\log q)$, satisfies $\Sigma\gg_\lambda\log q/\phi(q)$, and $h$
vanishes outside $[L-2K_2-2K,L]=[4.22,5]$ in his notation. We use this lemma only with $\lambda=0.348$, and Heath-Brown's
lemma below for smaller $\lambda_1$.

First suppose that $\rho_1$ does not exist. The lemma applies with $\lambda=0.348$, and since $h$ is bounded and vanishes
outside $[4.22,5]$, dividing by its supremum gives \eqref{eq:16} with $A_0=4.22$ and $A=5$, uniformly in reduced $a$.
Now suppose that $\rho_1$ exists. If $\lambda_1\ge0.348$, the same argument with $\lambda=0.348$ gives \eqref{eq:16}. If
$\lambda_1<0.348$, then $\chi_1$ and $\rho_1$ are real (Xylouris \cite[Table~11 and \S4.2]{Xylouris11}, recalled above), so
$\lambda_1>c$ by the exclusion of real zeros. In this range we apply Heath-Brown's \cite[Lemma~14.2]{HB92} directly:
for $\lambda_1<0.348$ it gives Linnik's theorem with $L=4.9$, as stated in \cite[p.~89]{Xylouris11} and
\cite[\S6]{Xylouris18}. Its weighted prime sum uses the
nonnegative triangle weight with $L=4.9$ and $K=0.25$, so it is supported on $[L-2K,L]=[4.4,4.9]\subset[4.22,5]$, and for
$c<\lambda_1<0.348$ it is $\gg_c\log q/\phi(q)$ for $q$ large in terms of $c$, uniformly in reduced $a$. Dividing by the
supremum of the weight again gives \eqref{eq:16}. Either way \eqref{eq:16} holds with $A_0=4.22$ and $A=5$. No
small-first-zero calculation is needed in this case.

\emph{Preprint case $A=3.99$ (only for Remark~\ref{rem:naslund}): $\cR$ empty or $u\ge0.1$.} Use Naslund
\cite[\S\S4, 11--12]{Naslund26}. With the fixed nonnegative bounded weight $h$ of \cite[Lemma~4.1]{Naslund26} at $3.99$,
supported on $[3.156342,3.99]$, vanishing at its endpoints, with Laplace transform $H$ satisfying $H(0)>0$, the input
\cite[Input~4.2]{Naslund26}, the definition of $W$ in \cite[Definition~4.3]{Naslund26}, the proof of \cite[Proposition~4.4]{Naslund26} and
\cite[Theorems~11.7 and~12.6]{Naslund26} give, for $\eta=10^{-6}$ and the fixed window $C_P$ of \cite[(4.2)]{Naslund26},
\[
 W=\frac1{H(0)}\sum_\chi\sum_{\lambda,|\mu|\le C_P}|H((1-\rho)\ell)|\le1-2\eta,\qquad
 \sum_{p\equiv a\,(q)}\frac{\log p}ph(\log p/\ell)\ge\frac{\ell H(0)}{\phi(q)}(1-W-\eta).
\]
The window lies inside $\cR$ for large $q$, so $W=0$ in the empty case. Theorem~11.7 covers $u\in[0.1,1.5)$ and
Theorem~12.6 covers $u\ge1.5$. Dividing by the fixed supremum of $h$ gives \eqref{eq:16}.

\subsection{A small first zero}
In the remaining range $c<u<0.10$ of the preprint case we use a numerical argument, following the method of
\cite[\S12.3]{Naslund26} but using only the published estimates of Heath-Brown. Use the rational parameters below; here
$x,y$ are auxiliary constants, unrelated to the counting variable.
\[
\begin{array}{c|ccccc|c}
 A&J&x&y&t_0&u_0&\text{range}\\\hline
 3.99&0.17&0.057&0.1554&2.55&0.096&c<u<0.10
\end{array}
\]
Here $B'=A-2J=3.65\ge A_0$. Write $m=t_0$ for $u\ge u_0$ and $m=1.09\log(1/u)$ for $u<u_0$. Every other zero in $\cR$
has $\lambda\ge m$, including further occurrences of the first zero, so that it is simple. The location inputs, for a
real first character with a real first zero bounded away from $0$ in parameter and $q$ large, are these.
\begin{itemize}
\item Heath-Brown's Lemmas~8.4 and~8.8 \cite{HB92}, as recorded in Naslund \cite[Input~7.2(b),(d)]{Naslund26}: other zeros of
$\chi_1$ have $\lambda\ge1.5\log(1/u)$, and zeros of other characters have $\lambda\ge(12/11-\eps)\log(1/u)$, for every
small fixed $\eps>0$; for $u\le0.20$ the first bound improves to $(2-\eps)\log(1/u)$. We use these only for $c<u<0.10$
with $c$ a fixed positive constant, the range in which they are valid; $u\to0$ was handled in Section~\ref{sec:close}.
\item For $u\le0.12$, Heath-Brown's Table~7 \cite{HB92} gives at least $2.56$ for other characters, as recorded in
Naslund \cite[Input~7.2(a),(c)]{Naslund26}. We have left slack in the table values.
\end{itemize}

Take $R>3$ fixed. For fixed $0<v\le R$ and nonprincipal $\chi$ with no zero at $\lambda<v$, $|\gamma|\le1$,
Heath-Brown's Lemma~13.3 \cite{HB92}, in the form \cite[(4.4)]{Xylouris11} and \cite[Input~12.3]{Naslund26} (stated for
$F_2$), gives for large $q$
\[
 J^{-2}\sum_{\lambda,|\mu|\le R}|F_2((1-\rho)\ell)|\le B_J(v)+o(1),\qquad
 B_J(v)=\frac{1-e^{-2Jv}}{6J^2v}+\frac{2Jv-1+e^{-2Jv}}{2J^2v^2}.
\]
This is the version with Burgess parameter at most $1/3$. Both terms decrease, by their representations
$(6J^2)^{-1}\int_0^{2J}e^{-vt}\,dt$ and $(2J^2)^{-1}\int_0^{2J}(2J-t)e^{-vt}\,dt$. Apply it at $v=c/2$ for $\chi_1$ and at
$v=t_0$ for all other characters, since $1.09\log(1/u_0)>t_0$.

For each other character with a zero in the fixed window let $s_\chi$ be the minimum of $\lambda$ over $|\gamma|\le1$, so
$s_\chi\ge m$. Put
\[
 a'=4/3+6x+2y,\qquad b'=2/3+4x,\qquad V=(2/3+2x+y)/(4xy).
\]
Heath-Brown's Lemma~11.1 \cite{HB92}, equivalently Xylouris \cite[Lemma~3.4]{Xylouris11} with constant weight one (and
\cite[Input~12.4]{Naslund26}), gives $\sum_\chi s_\chi/(e^{a's_\chi}-e^{b's_\chi})\le V+o(1)$ for fixed $x,y>0$, summed
over any set of nonprincipal characters with $s_\chi\le(\log\log\ell)/3$; our $s_\chi\le R$ qualify. Since
$Q(t)=(e^{-(B'-a')t}-e^{-(B'-b')t})/t=\int_{B'-a'}^{B'-b'}e^{-vt}\,dv$ decreases, the normalised zero sum for the
triangle is at most
\[
 e^{-B'u}+C(m)+o(1),\qquad C(m)=\Big(1+\frac1{3J}\Big)e^{-B'm}+B_J(t_0)\,V\,Q(m).
\]
Indeed, isolate the first occurrence using $|F_2(u)|\le J^2$, use $B_J(0)$ for the other zeros of its character, and
apply $e^{-B's_\chi}\le Q(m)s_\chi/(e^{a's_\chi}-e^{b's_\chi})$ to the rest. Thus the per-character errors are multiplied
by a bounded total weight.

Here $C(t_0)<0.291$, whereas $1-e^{-B'u_0}>0.295$. For $u\ge u_0$ this
suffices. For $u<u_0$, $C(1.09\log(1/u))/u$ increases with $u$, since $B'-a'>1/1.09$, by the integral for $Q$; its value at
$u_0$ is at most $C(t_0)/u_0$, whereas $(1-e^{-B'u})/u$ decreases. This leaves a fixed positive margin, since $u>c$.
Choosing the error in the prime inequality smaller than half the margin and taking $q$ large proves \eqref{eq:16} in the
remaining range. The rational check \texttt{triangle.py} (Appendix~\ref{app:comp}) bounds $e^{-x}$ for $x\ge0$ above and
below by consecutive Taylor sums of degrees $79$ and $80$.

Finally $A_0D$ is $4.22/5=0.844$ or $3.156342/3.99=75151/95000$, both greater than $0.79$, and $q_0^A\le X/512$, so for
$q=q_0$ every prime
in \eqref{eq:16} lies in the covered range for large $X$. On a covering interval $w(p/U_j)/U_j\gg1/p$. Therefore
$\sum_jM_{U_j}(q_0,n)\gg_c\log q_0$ by \eqref{eq:16} for each class and then averaging. There are $O(L)$ scales and
$\log q_0\gg L$, which proves \eqref{eq:15}.

\subsection{\texorpdfstring{Selecting $q_0$ and the end of the proof}{Selecting q0 and the end of the proof}}
By \eqref{eq:14} choose a fixed $H_0$ so large that the absolute contributions in \eqref{eq:12} of pairs with
$h_\rho>H_0$ total at most $m_0/8$, uniformly in the scales. Among the $O_{H_0}(1)$ remaining pairs keep only those with
$|C_\psi|>\eta'$, with a fixed $\eta'>0$ small enough to lose at most a further $m_0/8$. Let $q_*$ be the least common
multiple of their conductors ($q_*=1$ for an empty list). By \eqref{eq:6}, $q_*\mid B(\eta')N$, and $q_*$ has only
$O_{H_0}(1)$ possible values at this $X$, since the list before thresholding does not depend on $n$. For each value
$q_*>B$ the divisibility implies $q_*/(q_*,B(\eta'))\mid N$, which costs $O_{\eta'}(X/B+1)$ targets. Otherwise take
$q_0=q_*\lfloor B/q_*\rfloor\in[B/2,B]$.

All kept terms occur in \eqref{eq:13} with identical coefficients. The difference between \eqref{eq:12} and \eqref{eq:13}
is at most $m_0/4+o(1)$, since only omitted terms can differ. By \eqref{eq:15}, $R_U^{\rm prime}(n)>0$ for some $U$.
Together with Section~\ref{sec:close} the number of exceptions in $(X,2X]$ is
\[
 O(X^{1-0.251}+X/B)=O(X^{1-D}).
\]
There is no loss of $\eps$ at any endpoint. The constants may be very large, but all thresholds in the selection are
fixed before the possible values of the least common multiple are counted.

\subsection{Summation}
In all these results $n\mapsto N=2n+1$ is injective and $a=2k+1$ is positive. Summing over dyadic ranges of $n$ up to
$(X-1)/2$ gives the stated bounds, since each exponent is positive; bounded initial targets, including $3$, cost $O(1)$.
With $D=1/5$ this is Theorem~\ref{thm:uncond}; with $D=1/7.999$ it is the short alternative;
with $D=1/3.99$ it is Remark~\ref{rem:naslund}, since $1-100/399=299/399$. \qed

\section{\texorpdfstring{Proof of Theorem~\ref{thm:78}}{Proof of Theorem 2}}\label{sec:78}

Take $P=X^{0.45}$ and $U=X/32$. Beyond what \eqref{eq:11} provides at our cutoffs, we need a pointwise estimate only for
$1/8\le z\le1/5$. We give a short variant of the restricted-family argument of Pintz and Althöfer \cite[\S10]{PA26}.

\subsection{A restricted-family density estimate}
For a fixed odd squarefree $d$ and $1\le T\le K\le X$, let $\cF$ be the family of primitive characters
$\psi=(\cdot/d)\psi_t$ with $T\le t<2T$, $(t,d)=1$ and $dt\le K$. For $0.125\le z\le0.20$ and $\sigma=1-z$ we show
\begin{equation}\label{eq:17}
 \sum_{\psi\in\cF}\ \sum_{\beta\ge\sigma}(1+|\gamma|)^{-10}\ll_\nu X^\nu(K^{1/2}T^2)^{2z}.
\end{equation}

First, for coefficients supported on an interval of length $M\ge1$,
\[
 \sum_{\psi\in\cF}\Big|\sum_mc_m\psi(m)\Big|^2\ll(T^2+M)\sum_m|c_m|^2 .
\]
To prove this, absorb the common twist $(\cdot/d)$ into the coefficients, expand each primitive $\psi_t$ by its Gauss
transform, and bound the sum of squares by enlarging to all characters in the resulting residue sums; orthogonality costs
$\phi(t)/t\le1$. Then apply the dual polynomial estimate from the proof of \eqref{eq:2} at spacing $1/(4T^2)$, after
translating the interval to start at $1$ (modulation preserves moduli), with intervals of length $1/(4T^2+M)$ in that
proof. The family bound also holds for the maximum over initial segments, with an extra factor $O(\log^2(2M))$: pad to a
power of two, decompose each prefix into at most one dyadic interval per level, apply Cauchy's inequality and sum over
all intervals of each level.

Remove the conductor $1$, whose weighted count is $O(1)$. Put $D_0=\lfloor T^2\rfloor$, $V=K^{1/2}T^2$ and
$M_\psi(s)=\sum_{m\le D_0}\mu(m)\psi(m)m^{-s}$. At each zero $\rho$ counted in \eqref{eq:17}, Mellin inversion of
$e^{-x}$ gives
\begin{gather*}
 e^{-1/V}+\sum_{m>D_0}a_m\psi(m)m^{-\rho}e^{-m/V}=\frac1{2\pi i}\int_{(1/2-\beta)}L(\rho+s,\psi)M_\psi(\rho+s)\Gamma(s)V^s\,ds,\\
 a_m=\sum_{j\mid m,\ j\le D_0}\mu(j).
\end{gather*}
Start on the line $\Rp s=2$. There is no pole from $L$, and its zero at $\rho$ cancels the pole of $\Gamma$ at $s=0$.
Stirling's estimate $|\Gamma(x+iy)|\ll(1+|y|)^{x-1/2}e^{-\pi|y|/2}$ on fixed bounded vertical strips for $|y|\ge1$, with
polynomial growth of $L$ by the same strip interpolation as in Section~\ref{sec:analytic}, justifies the shift. Since
$e^{-1/V}\ge e^{-1}$, the count is bounded by a constant times the weighted sums of the squared integral and the squared
tail.

For the integral, Cauchy's inequality with the exponentially decaying kernel and convexity bound its square by
\[
 \ll_\nu V^{1-2\sigma}K^{1/2+\nu}\int_\R e^{-|u-\gamma|}(2+|u|)^{1/2+2\nu}|M_\psi(1/2+iu)|^2\,du .
\]
The shifted lines of $\Gamma$ have real parts in $[-1/2,-0.3]$, uniformly away from poles. The local zero count summed over
unit intervals bounds the weighted kernel sum per character by $O(L(2+|u|)^{-8})$ (split at $|u-\gamma|=|u|/2$). The family
sieve at each $u$ costs $O((T^2+D_0)\log(2D_0))$. Thus the total is $O_\nu(X^\nu V^{2z})$.

For the tail, truncate at $VL^2$ with negligible error, using $|a_m|\le\tau(m)$, the divisor function. On a block
$M<m\le2M$ with $M\ge D_0$, partial summation takes out $m^{-\beta}e^{-m/V}$ at a cost $\ll M^{-\sigma}$ times the maximum
of the partial sums with coefficients $a_mm^{-i\gamma}$. To handle the moving height, for any such polynomial $A(u)$ and
$\gamma\in[j,j+1]$ use
\[
 |A(\gamma)|^2\le2\int_j^{j+1}\big(|A(u)|^2+|A'(u)|^2\big)\,du,
\]
by the fundamental theorem of calculus and Cauchy's inequality. Take the maximum inside the integral and use the maximal
sieve for both sets of coefficients, the derivative introducing at most a logarithmic factor in their norm.
Multiplication by the local count $O(\log(2K(2+|j|)))$ and summation against $(1+|j|)^{-10}$ give the block bound
\[
 \ll_\nu X^\nu M^{-2\sigma}(T^2+M)M\ll_\nu X^\nu M^{2z}.
\]
Cauchy's inequality over the $O(L)$ blocks proves \eqref{eq:17}, after absorbing logarithms by reducing auxiliary losses.

\subsection{The savings}
In the proof of \eqref{eq:11}, replace the count on a block by the minimum of \eqref{eq:17} and \eqref{eq:9}. Apart from
$X^\nu$, after the factor $T^{-1/2}$ this gives
\[
 \min\big(K^zT^{4z-1/2},K^{4z}T^{-1/2}\big)\le K^{4z-3/8}.
\]
The first entry is nondecreasing in $T$ and the second decreasing, and they meet at $T=K^{3/4}$. With $K=P$ this saves
$z-0.45(4z-3/8)\ge0.00875$ pointwise in the limit of zero band width. For $0.20\le z\le0.225$ use \eqref{eq:11} up to
$K=X^{0.30}$, saving $z-0.30(3z)=0.1z$, and \eqref{eq:10} above it, saving $2z+0.30(1-4z)\ge0.46$ in squared norm. For
$0.225\le z\le0.35$ use \eqref{eq:10} for every conductor, saving $2z-0.45(40z/9-1)=0.45$. For $0.35\le z\le0.5$ the
saving $2z-0.45(6z/(1+z)-1)$ increases from $0.45$, by differentiation. Below real part $1/2$ the saving is $1-0.45$.

By hypothesis there are no zeros within $1/8$ of the line $\Rp s=1$. As in Section~\ref{sec:zeros}, for any fixed small
$\eps>0$ choose band widths and auxiliary losses below $\eps/100$, and small enough to retain half the pointwise margins.
The squared norm of all mean-square errors, including \eqref{eq:1}, the errors of Section~\ref{sec:local} and of
\eqref{eq:7}, is $\ll_\eps X^{0.55+\eps/2}$. The principal term is $\fS(N)+O(X^{-b_c})$ by \eqref{eq:8} at $r=1$. If $n$
is exceptional, then either the prime-power part or the absolute mean-square error is at least a fixed multiple of $1/L$
for large $X$, since $\fS(N)\gg1/\log\log X$. The first moment of Section~\ref{sec:zeros} and Chebyshev's inequality give
$O_\eps(X^{0.55+\eps})$ exceptions in $(X,2X]$, and dyadic summation proves Theorem~\ref{thm:78}. \qed

\section{\texorpdfstring{Proof of Theorem~\ref{thm:grh}}{Proof of Theorem 3}}\label{sec:grh}

This section is self-contained and uses its own notation, which overrides that of Sections~\ref{sec:setup}--\ref{sec:78}.
The argument is a variant of Suzuki's \cite{Suzuki17}; the main differences are a complete proof of the mean-square
estimate (Proposition~\ref{prop:ms}), common widths for the major arcs, a tapered denominator sum and the lower bound
\eqref{g:16} for the singular series. Only basic complex and Fourier analysis and elementary algebra are taken for
granted; in particular the prime estimate, the singular-series approximation and the large sieve are proved here.

\subsection{Change of variable}
As $N$ is odd, $a=2k+1$ with $k\ge0$. Put
\[
 m=(N-1)/2,\qquad F(k)=2k(k+1)=2(k+1/2)^2-1/2 .
\]
Then $m\equiv1\pmod4$, the problem is $m=p+F(k)$, and $4\mid F(k)$, which explains $p\equiv1\pmod4$. We work with
$M/2<m\le M$. Write $\Lam(p^j)=\log p$ for primes $p$ and $j\ge1$, and zero elsewhere.

\subsection{The prime estimate}
Write $z=M^{-1}-2\pi i\beta$, $\ell=\log(2M)$, use principal complex powers of $z$, and set
\[
 S(\alpha)=\sum_{n\ge1}\Lam(n)e^{-n/M}e(n\alpha).
\]

\begin{proposition}\label{prop:ms}
Assume GRH. For every real $M\ge2$, every integer $1\le q\le M$ and every $0\le h\le1/2$,
\begin{equation}\label{g:1}
 \sumstar_{a\bmod q}\int_{-h}^h\Big|S(a/q+\beta)-\frac{\mu(q)}{\phi(q)z}\Big|^2d\beta\le10^{26}qMh\ell^2 .
\end{equation}
\end{proposition}

The star denotes reduced residues, including the class $0$ when $q=1$. The large constants below are chosen for ease
of checking. Proposition~\ref{prop:ms} is an analogue of Lemma~1 of \cite{Suzuki17}, for whose proof Suzuki refers to
Languasco and Perelli \cite{LP94} and to Languasco and Zaccagnini \cite[Lemma~7]{LZ12}. Languasco and Perelli
treat $q=1$ \cite[(23)]{LP94}. Languasco and Zaccagnini work under GRH for $1\le q\le Q$ with $Q<N^{1/2}$, and their
lemma fixes the integration range $h=1/(qQ)$. What we add is a complete self-contained proof of the general form needed
here, for every $1\le q\le M$ and $0\le h\le1/2$, with an explicit constant and with imprimitive characters treated
directly.

\subsubsection{Uniform local bounds for the logarithmic derivative}
Take any character $\chi\bmod q$, extended by zero off the units, and let $\delta=1$ if $\chi$ is principal and $\delta=0$
otherwise; for now $q$ is arbitrary. We use orthogonality of characters on the units. (Translations of functions on a
finite abelian group are commuting unitary operators and have a common eigenbasis, obtained by diagonalising on
successive invariant eigenspaces; each eigenfunction is a multiple of a character, by evaluating its translates at the
identity. Normalisation gives orthogonality and Parseval with counting measure divided by the group order.)

For $\Rp s>1$ unique factorisation gives the absolutely convergent Euler product and
$D(s)=-L'(s,\chi)/L(s,\chi)=\sum\Lam(n)\chi(n)n^{-s}$. With $b=\delta\phi(q)/q$ we have
$|\sum_{n\le x}\chi(n)-bx|\le2q$ by complete periods. Thus
\[
 L(s,\chi)=\frac{bs}{s-1}+s\int_1^\infty\Big(\sum_{n\le x}\chi(n)-bx\Big)x^{-1-s}\,dx
\]
continues $L$ to $\Rp s>0$, with only the simple principal pole at $1$.

There are no zeros on $\Rp s=1$. For $\sigma>1$,
$\zeta(\sigma)^3|L(\sigma+it,\chi)|^4|L(\sigma+2it,\chi^2)|\ge1$ by logarithmic expansion and
$3+4\cos u+\cos2u=2(1+\cos u)^2$ on each coprime prime power (the others contribute positively). A zero at $1+it$
contradicts this as $\sigma\downarrow1$ unless $t=0$ and $\chi^2$ is principal. For a real nonprincipal character with a
zero at $1$, $\zeta(s)L(s,\chi)$ would be holomorphic on $\Rp s>0$. Its coefficients $\sum_{d\mid n}\chi(d)$ are
nonnegative, and at least $1$ on squares, by the prime-power factors. Taylor expansion about $2$ evaluated at $1/2$ would
then give convergence of the Dirichlet series at $1/2$, by expanding each $n^{-2}\exp((3/2)\log n)$ and interchanging
nonnegative terms; the squares contradict this. By GRH every zero in $\Rp s>0$ therefore has the form
$\rho=1/2+i\gamma$. For imprimitive characters the removed Euler factors have zeros only on $\Rp s=0$.

We now obtain absolute constants. Centre a disc at $s_0=2+it$, put $A=\log(2q(|t|+5))$, and let
$f(s)=(s-1)^\delta L(s,\chi)$. On $|s-s_0|\le R=1.99$ the integral above gives $|f|\le202q(|t|+5)^2$. At the centre
$|f|\ge1/2$, since the inverse Euler product has modulus at most $\sum n^{-2}<2$. Hence $|f/f(s_0)|\le\exp(6A)$.

In the variable $w=s-s_0$ divide $f/f(s_0)$ by the factors
\[
 B_a(w)=\frac{R(w-a)}{R^2-\bar aw}
\]
for all zeros $a=\rho-s_0$ of modulus at most $1.93$, with multiplicity. The quotient $g$ is holomorphic and bounded by
$\exp(6A)$, by the maximum principle, since $|B_a|=1$ on the boundary. Its value at $0$ has modulus at least
$(1.99/1.93)^r$ for $r$ factors, so $r\le200A$. In particular the number of ordinates in $[t-1/2,t+1/2]$ is at most $200A$.

On $|w|<1.93$, the function $H=\log(g(w)/g(0))$, with $H(0)=0$, has $\Rp H\le6A$. Schwarz's lemma applied to
$H/(12A-H)$ gives $|H|\le12A|w|/(1.93-|w|)$. Thus $|H|\le760A$ up to radius $1.90$, and $|H'|\le15200A$ up to radius $1.85$
by Cauchy's formula. The extra term in $B_a'/B_a-1/(w-a)$ is bounded by $1/(R-1.85)$. Consequently, away from poles and
for $|s-s_0|\le1.85$,
\[
 \Big|D(s)-\frac\delta{s-1}+\sum_{|\rho-s_0|\le1.93}\frac1{s-\rho}\Big|\le20000A .
\]
In particular
\begin{equation}\label{g:2}
 |D(1/4+it)|\le30000\log(2q(|t|+5)).
\end{equation}
For an integer $j$ with $|j|\ge3$ let $A_j=\log(2q(|j|+8))$. The three unit intervals covering $[j-1,j+2]$ contain at
most $600A_j$ zeros counted with multiplicity. Removing radii $1/(10000A_j)$ around their ordinates leaves some height in
$[j,j+1]$, at which $|D(\sigma+it)|\le3\cdot10^6A_j^2$ throughout $1/4\le\sigma\le2$, by the preceding disc bound. We
call these heights good.

\subsubsection{\texorpdfstring{An explicit formula for the integral of $\psi$}{An explicit formula for the integral of psi}}
Define $\psi(x,\chi)=\sum_{n\le x}\Lam(n)\chi(n)$. For $x>0$,
\begin{equation}\label{g:3}
 \begin{split}
 \Psi_1(x,\chi)&=\int_0^x\psi(v,\chi)\,dv=\frac1{2\pi i}\int_{(2)}D(s)\frac{x^{s+1}}{s(s+1)}\,ds\\
 &=\delta\frac{x^2}2-\sum_\rho\frac{x^{\rho+1}}{\rho(\rho+1)}+\frac1{2\pi i}\int_{(1/4)}D(s)\frac{x^{s+1}}{s(s+1)}\,ds .
 \end{split}
\end{equation}
Vertical lines run upwards. The kernel on any line $c>0$ satisfies $\frac1{2\pi i}\int_{(c)}y^s\,ds/(s(s+1))=(1-y^{-1})_+$:
close the contour to the left for $y>1$, picking up the poles at $0$ and $-1$, and to the right for $y\le1$, with no poles;
on semicircles of radius tending to infinity the denominator gives quadratic decay and $|y^s|\le y^c$. This proves the first
equality, by absolute convergence. Shift along the good heights. The horizontal integrals vanish by the quadratic
denominator, and the residue sum and remaining integral converge absolutely by \eqref{g:2} and the unit counts. This proves
\eqref{g:3}, including at integers $x$. (Its distributional derivative is the explicit formula for $\psi$; keeping one
integration avoids any convention at jumps.)

Multiply \eqref{g:3} by $z^2e^{-zx}$ and integrate over $x>0$. Absolute convergence justifies termwise integration, since the
two real parts are fixed and $\Rp z>0$. Using $\Gamma(s+2)=s(s+1)\Gamma(s)$ and the Laplace integral (by analytic
continuation from positive real $z$) gives
\begin{equation}\label{g:4}
 \begin{split}
 B_\chi(\beta)&=\sum_{n\ge1}\Lam(n)\chi(n)e^{-nz}-\delta/z\\
 &=-\sum_\rho\Gamma(\rho)z^{-\rho}+\frac1{2\pi}\int_\R D(1/4+iv)\Gamma(1/4+iv)z^{-1/4-iv}\,dv .
 \end{split}
\end{equation}
On the left we used $\Psi_1=\sum_{n\le x}(x-n)\Lam(n)\chi(n)$. We retain the whole of the last integral.

For both $\sigma=1/2$ and $\sigma=1/4$,
\[
 |\Gamma(\sigma+iv)|\le32e^{-\pi|v|/2}.
\]
Indeed the beta integral (change variables in the product of two gamma integrals to the sum and the proportion of the
first summand) gives $|\Gamma(1/2+iv)|^2=\pi/\cosh(\pi v)$, via $\int_0^\infty t^{s-1}/(1+t)\,dt=\pi/\sin(\pi s)$ for
$0<\Rp s<1$. For the latter, a keyhole contour with argument in $(0,2\pi)$ multiplies the integral by $1-e^{2\pi i(s-1)}$ and
gives the residue term $2\pi ie^{i\pi(s-1)}$, the small and large circles contributing nothing in the limit. For $1/4$ use
$|\mathrm B(1/4+iv,1/4)|\le\mathrm B(1/4,1/4)\le16$, by splitting at $1/2$, and $\Gamma(1/4)\ge4/e$.

\subsubsection{\texorpdfstring{Mean square of \eqref{g:4}}{Mean square of (9.4)}}
Return to $1\le q\le M$. Write each term of \eqref{g:4} as
\[
 |z|^{-\sigma}\exp(-i\sigma\arg z)\int_\R\exp(-iv\log|z|)\exp\big(v\arg z-\pi|v|/2\big)\,d\nu_\sigma(v).
\]
For $\sigma=1/2$ the measure has atoms with weights $-\Gamma(\rho)e^{\pi|\gamma|/2}$, with multiplicity. For $\sigma=1/4$
its density is $D(\sigma+iv)\Gamma(\sigma+iv)e^{\pi|v|/2}/(2\pi)$. On either half-line, after reflection if necessary, the
variation on $j\le|v|<j+1$, $j=0,1,\dots$, is bounded by
\begin{equation}\label{g:5}
 10^6\log(2q(j+6))\le C\ell(1+j/T),\qquad C=10^7,\quad1\le T\le\pi M .
\end{equation}
The first bound follows from \eqref{g:2}, the unit counts and the gamma bound. For the second use
$j+6\le(6+\pi M)(1+j/T)$ and $\log(1+j/T)\le j/T$. Put atoms at $0$ on one side only.

We use the following inequality for a finite complex measure $\lambda$ on $[0,\infty)$ whose variations on $[j,j+1)$ are
$b_j$:
\begin{equation}\label{g:6}
 \int_0^1\Big|\int e^{\pm iuv}\,d\lambda(v)\Big|^2du\le40\sum_{j\ge0}b_j^2 .
\end{equation}
Majorise the indicator of $[0,1]$ by $\exp(1-u^2)$. Its Fourier integral is $e\sqrt\pi\exp(-v^2/4)$ (complete the square).
The resulting matrix on bins is bounded entrywise by $e\sqrt\pi\exp(-((|j-k|-1)_+)^2/4)$, whose row sums are at most
$e\sqrt\pi(3+2\sqrt\pi)<40$. Apply $2b_jb_k\le b_j^2+b_k^2$.

Put $t=2\pi M|\beta|$. For $t\le1$ the damping in the integral is at most $\exp(-\pi|v|/4)$. Taking $T=1$ in \eqref{g:5},
$\sum_{j\ge0}(1+j)e^{-\pi j/4}<4$ and $|z|^{-\sigma}\le\sqrt M$ give $|B_\chi|\le16C\sqrt M\ell$.

Fix one sign of $\beta$ and consider $T\le t\le2T$, $1\le T\le\pi M$. Make the change of variable
\[
 u=\log(M|z|/T)=\tfrac12\log(1+t^2)-\log T,\qquad0\le u\le\tfrac12\log5<1,\qquad|d\beta|\le(T/M)\,du,
\]
since $dt/du=t+1/t\le3T$. The side with $v\arg z\le0$ has damping at least as strong as in the small range, and its
integral before the prefactor is bounded by $4C\ell$, using \eqref{g:5} with $T=1$ for that side. On the other side put
$v'=|v|$ and $\theta=\arctan(1/t)$. Then $1/(4T)\le\theta\le1/T$, by integrating $(1+x^2)^{-1}$ up to $1/t$. Expand the
damping as
\[
 e^{-\theta v'}=\sum_{k\ge0}(1-T\theta)^ke^{-v'/T}\frac{(v'/T)^k}{k!}.
\]
Absorb the fixed phase $\exp(-iv\log(T/M))$ into the measure. With $x=v'/T$ we have $e^{-x}x^k/k!\le(8/7)^ke^{-x/8}$, by the
exponential series. The sum of squared bin variations of the $k$-th weighted measure, before the multiplier $(1-T\theta)^k$,
is at most
\[
 (C\ell)^2(8/7)^{2k}\sum_{j\ge0}(1+j/T)^2e^{-j/(4T)}\le300T(C\ell)^2(8/7)^{2k},
\]
since the sum is at most $e^{1/4}T\int_0^\infty(1+x)^2e^{-x/4}\,dx=164e^{1/4}T$. Thus \eqref{g:6} and the triangle inequality
in $L^2(du)$ bound the integral on this side by
\[
 \sqrt{12000T}\,C\ell\sum_{k\ge0}(6/7)^k\le770C\ell\sqrt T .
\]
The expansion converges absolutely under the integral, by \eqref{g:5} and the damping $e^{-v'/(4T)}$. No assumption on the
spacing of zeros is made.

Since $|z|^{-\sigma}\le(M/T)^\sigma\le2\sqrt{M/T}$ for both values of $\sigma$ and $T\le\pi M$, combining the four pieces
gives an $L^2(du)$ norm at most $10^4C\sqrt M\ell$. Hence the squared integral in $\beta$ over this one-sided block is at most
$10^8C^2T\ell^2$. For $H=2\pi Mh\ge1$ use $T=1,2,4,\dots\le H$ on both sides, with $\sum T\le2H$; for $H<1$ only the small
range occurs. In all cases, including $h=0$,
\begin{equation}\label{g:7}
 \int_{-h}^h|B_\chi|^2\,d\beta\le(512+8\pi\cdot10^8)C^2Mh\ell^2\le10^{24}Mh\ell^2 .
\end{equation}

\subsubsection{Passage to reduced additive frequencies}
For units $r$ modulo $q$ put
\[
 d_r=\sum_{n\equiv r\ (q)}\Lam(n)e^{-nz}-1/(\phi(q)z).
\]
Character Parseval gives $\sum_r^*|d_r|^2=\sum_{\chi\bmod q}|B_\chi|^2/\phi(q)$, since the character transform of the constant
subtracts exactly the principal pole. For reduced $a$, $\sum_r^*e(ar/q)=\mu(q)$, by inserting $\sum_{d\mid(r,q)}\mu(d)$ and
summing geometric series: after imposing $d\mid r$ the inner sum vanishes unless $q/d\mid a$, which for reduced $a$ leaves
only $d=q$. Thus the part of the error coming from units is $\sum_r^*d_re(ar/q)$. Its square summed over reduced $a$ is at most
its sum over all $a$, which is exactly $q\sum_r^*|d_r|^2$ by additive orthogonality. Integration and \eqref{g:7} give
$10^{24}qMh\ell^2$, the number of characters cancelling exactly.

The other terms come from prime powers $p^k$ with $p\mid q$. For each such prime, by comparison with a decreasing integral,
\[
 (\log p)\sum_{k\ge1}e^{-p^k/M}\le(\log p)\int_0^\infty e^{-p^v/M}\,dv=\int_1^\infty e^{-y/M}\frac{dy}y\le\log M+1\le2\ell .
\]
There are at most $\log M/\log2$ such primes, so the total modulus is at most $3\ell^2\le6\sqrt M\ell$, using
$\log(2M)\le2\sqrt M$. Twice each squared contribution gives \eqref{g:1}, since $2\cdot10^{24}+144<10^{26}$. This includes
nonsquarefree $q$, for which the indicated main term vanishes. \qed

\subsection{The theta function of odd squares}
Set
\begin{gather*}
 W(\alpha)=\sum_{k\ge0}e^{-F(k)/M}e(F(k)\alpha),\\
 H(a,h;q)=\sum_{b\bmod q}e\big((aF(b)+hb)/q\big),\qquad H(a;q)=H(a,0;q).
\end{gather*}
For $(a,q)=1$ we have $|H(a,h;q)|\le2\sqrt q$ (Lemma~\ref{lem:complete}). In fact, for $h=0$ the square $|H(a;q)|^2$ is $q$
for odd $q$, $2q$ for $2\parallel q$, $4q$ for $4\parallel q$, and $0$ for $8\mid q$: for even $q$ the shift $q/2$ contributes
phase $1$, and when $4\mid q$ the two odd quarter shifts give phase $e(a(q/8+1/2))$, equal to $1$ or $-1$ respectively.

Because $F(-1-k)=F(k)$, summing over all integers doubles $W$. Splitting into classes modulo $q$ gives
\begin{multline}\label{g:8}
 W(a/q+\beta)=\frac{\sqrt{\pi/8}\,e^{z/2}}{q\sqrt z}\\
 \times\sum_{h\in\Z}H(a,h;q)\,e\Big(\frac h{2q}\Big)\exp\Big(-\frac{\pi^2h^2}{2q^2z}\Big).
\end{multline}
Indeed the periodic function $\sum_{l\in\Z}\exp(-2zq^2(l+x)^2)$ has Fourier coefficients
\[
 \sqrt{\pi/(2z)}\,q^{-1}\exp\big(-\pi^2h^2/(2q^2z)\big),
\]
by unfolding and the Gaussian integral, first for real $z>0$ and then by
analyticity. Absolute convergence and uniqueness of Fourier coefficients give the identity at $x=(b+1/2)/q$.

Put $U_{a,q}(\beta)=\sqrt{\pi/8}\,H(a;q)/(q\sqrt z)$. As $\Rp(1/z)=1/(M|z|^2)$, the sum over positive $h$ of the Gaussian
factors, in absolute value, is at most its integral from $0$, which is $\ll q\sqrt M|z|$. Also $|e^{z/2}-1|\le|z|e^{1/(2M)}/2$
by integrating along the segment. Thus
\begin{equation}\label{g:9}
 |W(a/q+\beta)-U_{a,q}(\beta)|^2\ll qM|z|,\qquad|W(a/q+\beta)|^2\ll(q|z|)^{-1}+qM|z| .
\end{equation}
These bounds require only $M\ge2$.

\subsection{Circle dissection and mean square}
\emph{Elementary sums.} We need $\psi(x,1)=\sum_{n\le x}\Lam(n)\ll x$, where $1$ denotes the character modulo $1$. The
difference $\Psi_1(x,1)-x^2/2$ in \eqref{g:3} is $O(x^{3/2})$ for $x\ge1$, by the unit counts and \eqref{g:2}, and
$x\psi(x,1)\le\Psi_1(2x,1)$. Consequently
\[
 \int_0^1|S|^2=\sum_{n\ge1}\Lam(n)^2e^{-2n/M}\ll M\log M,
\]
by $\Lam(n)\le\log n$ and summing in blocks $jM<n\le(j+1)M$ with exponential decay. Also
\[
 \sum_{q\le y}\frac q{\phi(q)}\ll y,\qquad\sum_{q\le y}\frac1{\phi(q)}\ll\log(2y)\qquad(y\ge1).
\]
The first follows on expanding $q/\phi(q)=\sum_{d\mid q}\mu^2(d)/\phi(d)$, since $\prod_p(1+1/(p(p-1)))<\infty$; partial
summation gives the second.

\emph{Common widths.} For large real $M$ take
\[
 Q=\lceil\sqrt{M\log M}\rceil,\qquad P=M/Q,\qquad D=P/2^j\quad(j\ge0,\ D\ge1).
\]
Group the denominators $D/2<q\le D$ and give all fractions in this block the same radius $b_D=2/(DQ)$. These major arcs
on $\R/\Z$ are disjoint, since distinct fractions are at distance at least $1/(qq')$ and the two radii sum to at most
$2(q+q')/(qq'Q)<1/(qq')$ for $Q>4P$. (For large $M$ we have $Q>4P$ and $1/M\le b_D\le1/2$.) Write $\mathfrak M$ for their
union and $\mathfrak m$ for the complement. On each arc write $\alpha=a/q+\beta$ and set
\[
 T(\alpha)=\mu(q)/(\phi(q)z),\qquad U(\alpha)=U_{a,q}(\beta);
\]
both are zero on $\mathfrak m$.

\emph{Minor arcs.} Among the $Q+1$ fractional parts $j\alpha$, $0\le j\le Q$, two fall into the same one of $Q$ equal bins.
Subtracting and reducing gives $|\alpha-a/q|\le1/(qQ)$ on the circle with $q\le Q$. On $\mathfrak m$ this forces $q>P$, since
$b_D\ge1/(qQ)$ in every major block. Now \eqref{g:9} gives
\begin{equation}\label{g:10}
 |W|^2\ll M/P+Q+M/Q\ll Q,\qquad\int_{\mathfrak m}|SW|^2\ll QM\log M .
\end{equation}

\emph{Major arcs.} Here $|\beta|\le2/(qQ)$, so $q|z|\le(P+4\pi P)/M$ and $q^2M|z|^2\ll1$. By \eqref{g:9},
$|W|^2\ll1/(q|z|)$ and $|W-U|^2\ll P$. For fixed $q$ and all its reduced classes together, the integral of $|(S-T)W|^2$ over
$|\beta|\le1/M$ is $\ll(M/q)q\ell^2=M\ell^2$ by \eqref{g:1}. On $v<|\beta|\le2v$ cut to the arc, with $v=2^k/M$, $k\ge0$,
$v<b_D$, it is $\ll(qv)^{-1}qMv\ell^2=M\ell^2$ by \eqref{g:1} with $h=\min(2v,b_D)$. There are $O(1+\log(P/q))$ such ranges,
including the central one, since $Mb_D=2P/D$; their number summed over $q$ is $O(P)$, by comparison with
$\int_0^P\log(P/x)\,dx=P$. Also $\int_\R|z|^{-2}\,d\beta=M/2$. Therefore
\begin{equation}\label{g:11}
 I_1=\int_{\mathfrak M}|(S-T)W|^2\ll PM\ell^2,\qquad I_2=\int_{\mathfrak M}|T(W-U)|^2\ll PM\sum_{q\le P}\frac1{\phi(q)}\ll PM\ell .
\end{equation}
Use $SW-TU=(S-T)W+T(W-U)$ on $\mathfrak M$. Put
$R(m)=\sum_{n+F(k)=m,\ n\ge1,\ k\ge0}\Lam(n)$ and $V(m)=e^{m/M}\int_0^1TU\,e(-m\alpha)\,d\alpha$. The $m$-th Fourier
coefficient of $SW$ is $e^{-m/M}R(m)$, by absolute convergence. Bessel's inequality, \eqref{g:10} and \eqref{g:11} give
\begin{equation}\label{g:12}
 \sum_{M/2<m\le M}|R(m)-V(m)|^2\ll(M\log M)^{3/2}.
\end{equation}

\subsubsection{Extension on a dyadic interval}
Define
\[
 c_{a,q}=\frac{\mu(q)H(a;q)}{q\phi(q)},\qquad A_q(m)=\sumstar_{a\bmod q}c_{a,q}e(-ma/q),\qquad B_D(m)=\sum_{D/2<q\le D}A_q(m).
\]
For any coefficients $d_{a,q}$ on reduced fractions with denominator at most $P$,
\begin{equation}\label{g:13}
 \sum_{M/2<m\le M}\Big|\sum_{q,a}d_{a,q}e(-ma/q)\Big|^2\ll M\sum_{q,a}|d_{a,q}|^2 .
\end{equation}
This is the large sieve proved as for \eqref{eq:2}, with intervals of length $1/M$ centred at the fractions, whose spacing
is at least $P^{-2}\ge M^{-1}$; the constant is $1+4\pi$.

Lemma~\ref{lem:complete} gives $\sum_a^*|c_{a,q}|^2\le4/(q\phi(q))$, so $\sum_{D/2<q\le D}\sum_a^*|c_{a,q}|^2\ll D^{-1}$ by the
elementary sums. Thus $\|B_D\|_2\ll\sqrt{M/D}$ with counting measure on $M/2<m\le M$. The common widths give the exact
identity
\[
 V(m)=\sqrt{\pi/8}\,e^{m/M}\sum_DB_D(m)\int_{-b_D}^{b_D}z^{-3/2}e(-m\beta)\,d\beta .
\]
The integral over $|\beta|>b_D$ is $\ll m^{-1}b_D^{-3/2}$, by one integration by parts on each ray, since $|z|\ge2\pi|\beta|$
and $|(z^{-3/2})'|=3\pi|z|^{-5/2}$. Hence the total extension error in $\ell^2$ norm is
\[
 \ll\sum_D\sqrt{M/D}\,(DQ)^{3/2}/M\ll PQ^{3/2}/\sqrt M=\sqrt{MQ}.
\]
Here the lower endpoint $M/2$ matters. Fourier inversion gives $\int_\R z^{-3/2}e(-m\beta)\,d\beta=e^{-m/M}\sqrt m/\Gamma(3/2)$,
from the Laplace transform of $\one_{x>0}e^{-x/M}\sqrt x/\Gamma(3/2)$. Both the function and its transform are integrable,
and inversion at $m>0$ also follows by inserting $e^{-\pi\eps\beta^2}$ and letting the resulting normalised Gaussian
convolution tend to the function there. Since $\Gamma(3/2)=\sqrt\pi/2$, the extended expression is
$\sqrt{m/2}\sum_{q\le P}A_q(m)$.

\subsubsection{Tapering the denominator sum}
Put
\[
 C_P(m)=\sum_{q\le P}(1-q/P)A_q(m).
\]
The squared cost of this replacement, after multiplication by $\sqrt{m/2}$, is by \eqref{g:13}
\[
 \ll M^2\sum_{q\le P}\frac{(q/P)^2}{q\phi(q)}\ll M^2/P=MQ .
\]
Thus \eqref{g:12} and the triangle inequality give
\begin{equation}\label{g:14}
 \sum_{M/2<m\le M}\big|R(m)-\sqrt{m/2}\,C_P(m)\big|^2\ll(M\log M)^{3/2}.
\end{equation}
The taper allows the absolutely integrable kernel of \eqref{g:3} to be used for a uniform approximation.

\subsection{The singular series and its sign}
\subsubsection{Local factors}
Fix $m\equiv1\pmod4$, $M/2<m\le M$ and $N=2m+1$. Write $r_q(t)=\sum_a^*e(at/q)$ for the Ramanujan sum. Then
\[
 A_q(m)=\frac{\mu(q)}{\phi(q)}\frac1q\sum_{b\bmod q}r_q\big(F(b)-m\big).
\]
This is multiplicative in $q$ by the Chinese remainder theorem: for coprime moduli the reduced fractions with product
denominator are exactly the sums modulo $1$ of reduced fractions of the two moduli, bijectively, so the Ramanujan sums
multiply and the averages over $b$ separate. Also $A_1=1$ and nonsquarefree terms vanish. For a prime $p$,
$r_p(t)=p\one_{p\mid t}-1$, so
\[
 A_p(m)=\frac{1-\#\{b\bmod p:F(b)\equiv m\ (p)\}}{p-1}.
\]
At $2$ this is $1$, since $m$ is odd. At odd $p$ the equation is $(2b+1)^2\equiv N\pmod p$ and $A_p(m)=-(N/p)/(p-1)$,
including the value $0$ when $p\mid N$. Thus the product over all $p$ in the variable $m$ is $2\fS(N)$, where
\[
 \fS(N)=\prod_{p>2}\Big(1-\frac{(N/p)}{p-1}\Big)
\]
in order of increasing primes, and the archimedean factor $\sqrt{m/2}$ turns this into $\sqrt{N-1}\,\fS(N)$.

The symbols are values of a nonprincipal character. On odd integers $u$ put
\[
 \chi_N(u)=(-1)^{(u-1)/2}(u/N),
\]
with the Jacobi symbol (the product of Legendre symbols over the prime factors of $N$ with repetition), and set
$\chi_N=0$ on even integers. This is a character modulo $4N$. It is nonprincipal, since it takes the value $-1$ at
$u\equiv1\pmod N$, $u\equiv3\pmod4$. For odd primes $p$ it takes the value $(N/p)$, by reciprocity, since
$N\equiv3\pmod4$.

For completeness, for an odd prime $p$ and positive odd $u$ coprime to $p$, reduce $ju$, $1\le j\le(p-1)/2$, to signed
representatives in $(-p/2,p/2)$. Their absolute values permute $1,\dots,(p-1)/2$, since no two such $j$ are equal up to
sign modulo $p$. Comparing products gives $u^{(p-1)/2}\equiv(-1)^v\pmod p$ for $v$ negative signs. This power equals the
Legendre symbol modulo $p$: it is $1$ on squares by Fermat's identity, the polynomial for the value $1$ has no further
roots, and its square is $1$. This also proves multiplicativity. Summing the least positive residues modulo $2$ shows
$v\equiv\sum_j\lfloor ju/p\rfloor\pmod2$, since each change from an absolute value $r$ to $p-r$ changes parity and $u$
is odd. For $u$ a distinct odd prime, this floor sum and the one with $p,u$ interchanged count the lattice points on the
two sides of the diagonal $k=ju/p$ in $1\le j\le(p-1)/2$, $1\le k\le(u-1)/2$, with none on it; their sum is
$(p-1)(u-1)/4$. Multiplying the resulting reciprocity signs over the factors of $N$ proves the assertion, since
$(ab-1)/2\equiv(a-1)/2+(b-1)/2\pmod2$ for odd $a,b$. If $p\mid N$ both symbols vanish.

\subsubsection{Convergence and a uniform lower bound}
For any nonprincipal $\chi\bmod d$, \eqref{g:3} gives $|\Psi_1(x,\chi)|\ll x^{3/2}\log(2d)$ for $x\ge1$. Indeed the zero
sum divided by $x^{3/2}$ and the vertical integral divided by $x^{5/4}$ are bounded by constant multiples of
$\sum_{j\ge0}\log(2d(j+6))/(1+j^2)$. Average $\psi$ over $[x,x+x^{3/4}]$ and compare with $\psi(x,\chi)$; each intervening
integer changes the sum by at most $\log(2x)$, so
\[
 |\psi(x,\chi)|\ll x^{3/4}\log(2dx)\qquad(x\ge2).
\]
Indeed the average is $(\Psi_1(x+x^{3/4},\chi)-\Psi_1(x,\chi))/x^{3/4}$, and its difference from $\psi(x,\chi)$ is at most
$(1+x^{3/4})\log(2x)$; no monotonicity is needed. Partial summation for real $\sigma\ge1$ gives
\begin{equation}\label{g:15}
 \Big|\sum_{n>y}\frac{\Lam(n)\chi(n)}{n^\sigma\log n}\Big|\ll y^{-1/4}\log(2dy)\qquad(y\ge2).
\end{equation}
At $\sigma=1$ use the endpoint term and integrate $O(t^{-5/4}\log(2dt))$ from $y$ to infinity. The same bound holds
uniformly for partial tails ending at any larger point, so the extra decreasing weight $n^{1-\sigma}$ preserves it, by
summation by parts.

By continuity from $\sigma>1$, for $\chi=\chi_N$ the logarithm of $L(1,\chi)$ is given by the real series in \eqref{g:15}
starting at $n=2$. In particular $L(1,\chi)>0$. The Euler product in prime order converges to this value, by absolute
convergence of the higher-power logarithmic terms ($\sum_p\sum_{j\ge2}1/(jp^j)<\infty$). Put $y=(\log(3d))^8$, $d=4N$.
The tail in \eqref{g:15} is $O(1)$. For $\eta=1/\log y$,
\[
 \log L(1,\chi)\le\sum_{2\le n\le y}\frac{\Lam(n)}{n\log n}+O(1)\le\log\zeta(1+\eta)+\eta\sum_{n\le y}\frac{\Lam(n)}n+O(1)\le\log(1+\log y)+O(1).
\]
Here $1-n^{-\eta}\le\eta\log n$, the untwisted bound $\psi(x,1)\ll x$ gives $\sum_{n\le y}\Lam(n)/n\ll\log y$, and the
integral test bounds $\zeta$. Thus $L(1,\chi_N)\ll\log\log(3d)$.

The product
\[
 J_N(s)=\prod_{p>2}\frac{1-\chi_N(p)p^{-s}/(p-1)}{1-\chi_N(p)p^{-1-s}}
\]
is absolutely convergent and uniformly bounded on $\Rp s\ge-1/8$: subtracting $1$ from each factor gives $O(p^{-15/8})$,
since the denominator is bounded away from zero. At $s=0$ the factors are positive and their product is uniformly bounded
below: their differences from $1$ have modulus at most $1/(p-1)^2\le1/4$, with summable bounds. We have proved
\begin{equation}\label{g:16}
 \fS(N)=J_N(0)/L(1,\chi_N)\gg1/\log\log(12N)>0 .
\end{equation}
The character already omits $2$ and the primes dividing $N$ in both products. This accounts for the single power of
$\log\log$ in the lower bound.

\subsubsection{Uniform control of the taper}
We need an off-axis bound for moving contours. For any nonprincipal character modulo $d$, GRH implies
\begin{equation}\label{g:17}
 |1/L(\sigma+it,\chi)|\ll_\eps(2d(|t|+5))^\eps\qquad(\sigma\ge7/8,\ \eps>0).
\end{equation}
To avoid any loss depending on the conductor: in $\Rp s>1/2$ take the analytic logarithm $g=\log L$ agreeing with the
Euler series on $\Rp s>1$. For centre $2+it$ and radius $11/8$, the continuation formula above gives
$\Rp g\ll\log(2d(|t|+5))$. At the centre $|g|\le\log\zeta(2)$. Applying the Schwarz argument used above to $g-g(2+it)$ on
this disc gives $|g|\ll\log(2d(|t|+5))$ at radii up to $5/4$. On radius $1/2$, $|g|\le\log\zeta(3/2)$. The maximum modulus
on radius $9/8$ is therefore
\[
 \ll(\log(2d(|t|+5)))^\lambda,\qquad\lambda=\log\big((9/8)/(1/2)\big)/\log\big((5/4)/(1/2)\big)<1 .
\]
Indeed on the annulus the affine function of $\log$ radius that interpolates the two boundary bounds for $\log|g|$
majorises $\log|g|$, by the maximum principle (at zeros the latter tends to $-\infty$); the same bound holds inside by the
maximum principle on the disc. This covers $7/8\le\sigma\le2$, and the Euler series suffices to the right.
Exponentiating and using $Cu^\lambda\le\eps u+O_\eps(1)$ gives \eqref{g:17}.

For $\Rp s>0$, absolute convergence and the local factors give
\[
 G_m(s)=\sum_{q\ge1}A_q(m)q^{-s}=(1+2^{-s})J_N(s)/L(1+s,\chi_N).
\]
Thus $G_m$ is holomorphic in the strip $-1/8\le\Rp s\le1$ (the same product bounds hold slightly further left). By the
kernel of \eqref{g:3}, summing on the original line by absolute convergence,
\[
 C_P(m)=\frac1{2\pi i}\int_{(1)}G_m(s)\frac{P^s}{s(s+1)}\,ds=2\fS(N)+O_\eps\big(P^{-1/8}(4N)^\eps\big)\qquad(0<\eps<1).
\]
In shifting to $\Rp s=-1/8$ we cross only the pole at $0$. The horizontal integrals vanish by \eqref{g:17}, and the new
line is absolutely integrable with weight $O_\eps((1+|t|)^{-2+\eps})$. With $\eps=1/64$, $N=2m+1\le2M+1$ and
$P\asymp\sqrt{M/\log M}$ the error is $O(M^{-1/32})$. Hence uniformly on this progression, for all sufficiently large $M$,
\begin{equation}\label{g:18}
 \sqrt{m/2}\,C_P(m)\ge c\sqrt M/\log\log M
\end{equation}
with an absolute $c>0$, by \eqref{g:16}. We use the approximation only for this inequality: squaring the pointwise error
and adding it to \eqref{g:14} would not give the required precision.

\subsection{Counting exceptions}
\emph{Prime powers.} Let $B(m)$ be the part of $R(m)$ with $n=p^j$, $j\ge2$. Summing first over such powers and allowing
all $k$ with $F(k)\le M$,
\[
 \sum_{m\le M}B(m)\ll\sqrt M\sum_{2\le j\le\log M/\log2}\ \sum_{p\le M^{1/j}}\log p\ll\sqrt M\big(\sqrt M+M^{1/3}\log M\big)\ll M,
\]
by the untwisted bound above. So for at most $O(\sqrt M\log\log M)$ indices can $B(m)$ reach half the lower bound in
\eqref{g:18}.

\emph{Final division.} Every remaining exception in the block, with $m\equiv1\pmod4$, has $R(m)=B(m)$, and so contributes at
least $c^2M/(4(\log\log M)^2)$ to \eqref{g:14}. There are therefore
\[
 \ll\sqrt M(\log M)^{3/2}(\log\log M)^2
\]
such indices, a bound that absorbs the discarded ones. Starting at $M=(X-1)/2$, halve $M$ down to a fixed absolute lower
cutoff. The square roots sum geometrically, the logarithmic factors are bounded by their values at the top, and the
finitely many small inputs contribute $O(1)$. This proves Theorem~\ref{thm:grh}. \qed

\begin{remark}
The argument allows isolated large deviations and gives no individual guarantee. A single missing target costs only of
order $M/(\log\log M)^2$ at the threshold of \eqref{g:18}, far below the total in \eqref{g:14}.
\end{remark}

\section{\texorpdfstring{Proof of Theorem~\ref{thm:ap}}{Proof of Theorem 4}}\label{sec:ap}

This section is again self-contained in notation. Several letters ($q$, $B$, $L$, $C$, $K$, $P$, $Q$, $T$, $U$, $W$) are
reused with meanings fixed locally; we follow the names in the programs of Appendix~\ref{app:comp}, so that each
inequality can be matched with the line of code that certifies it.

\subsection{Ranges and idea}
Take $a=2k+1$ and $m=(N-a^2)/2$, and put $X=\sqrt N/2$ (in this section only). Where $|a|<\sqrt N$ we have $0<m<2X^2$ and
$m\equiv1\pmod4$. The proof uses three overlapping ranges.
\begin{itemize}
\item For $N\le1.3\cdot10^{10}$: direct verification.
\item For $1.01^{1100}\le X\le1.01^{8040}$: an interval-sieve certificate (Section~\ref{ssec:middle}).
\item For $\log X\ge79.75$: a weighted sieve (Sections~\ref{ssec:scale}--\ref{sec:largerange}).
\end{itemize}
In the last range the key point is that an upper-bound sieve square equal to $1$ on integers with no small prime factor
(no \emph{hit}) can still be large on integers with exactly one hit. We retain these integers with a weight depending on
the hit prime, and in estimating the cost of larger prime factors we adjust the square so that it majorises both weights
at once. In the final unbounded block the no-hit contribution is about $2.170$, the one-hit contribution $0.415$, and the
joint upper bound costs about $2.581$; the certified margin after losses is positive. All numerical work in the proof uses
only integers and rationals. Floating-point searches were used only to choose weights.

\subsection{Local facts and the external estimate}\label{ssec:local}
For each odd prime $p$, divisibility of $m$ by $p$ specifies at most two classes of $k$ modulo $p$, since the quadratic
$(2k+1)^2\equiv N$ is over a field in which $2$ is invertible. If $p\nmid N$, each root lifts uniquely modulo $p^2$, by
solving a linear equation in the next digit with nonzero derivative. If $p\mid N$ there is just one class, and $p^2\mid m$
requires $p^2\mid N$, since then $p\mid a$. At the primes of a sieving list we pad the actual classes to two distinct
classes containing them, and call membership of either a \emph{hit}. A hit may be artificial; all estimates below allow for
this. Since $m$ is odd, the prime $2$ plays no role.

The only external number-theoretic input is the following explicit Mertens estimate of Dudek and Johnston
\cite[Appendix, Lemma~A.1, (A.1)--(A.2)]{DJ25}. With $M(x)=\prod_{p\le x}(1-1/p)^{-1}$ and $\gamma$ Euler's constant,
\[
 e^\gamma\log x<M(x)<e^\gamma\log x+2e^\gamma/\sqrt x\qquad(2\le x\le4\cdot10^9),
\]
\[
 \frac{e^\gamma\log x}{1+0.841/(\log x)^3}\le M(x)\le\frac{e^\gamma\log x}{1-0.841/(\log x)^3}\qquad(x\ge\exp(22)).
\]
Part (A.2) is Vanlalngaia's Theorem~5 \cite{Vanlalngaia17} at $\eps=-1$. We use the lemma including its finite part (A.1);
see Appendix~\ref{app:comp} for an independent recomputation of (A.1) over $[2,4\cdot10^9]$. No linear or higher-dimensional
sieve theorem is assumed.

The two ranges overlap, since $e^{22}<4\cdot10^9$. For $x\ge95000$ the ratio $M(x)/(e^\gamma\log x)$ lies between
$1/1.00008$ and $1.0006$, also for left limits, because $0.841/22^3<0.00008$ and $2/(\sqrt x\log x)<0.0006$. Consequently
\begin{equation}\label{a:1}
 \sum_{u\le p<v}\frac2p\le2\log\frac{\log v}{\log u}+0.002\qquad(v>u\ge95000),
\end{equation}
by taking logarithms of the ratio of left limits and using $\log(1+t)\le t$.

\subsection{The two finite checks}\label{ssec:middle}
\emph{Direct range.} The program \texttt{three.c} adds one at the multiples of each prime power up to $2.5\cdot10^7$; a zero
count when the outer loop reaches an integer at least $2$ identifies a prime, since every composite has a smaller prime
divisor. The counters fit in bytes since $2^{25}>2.5\cdot10^7$, and the largest power multiplication is at most
$(2.5\cdot10^7)^2$. For each input from $11$ in steps of $8$ the program maintains the largest admissible odd integer,
starting at $3$; at most one increase by $2$ is needed per step, since successive odd squares from $9$ on differ by more than
$8$. It descends until a successful lookup, checking positivity of the candidate and the table range. The number of inputs is
$\lfloor(13000000000-11)/8\rfloor+1=1624999999$. The four-factor check \texttt{check.c} (Appendix~\ref{app:r5}) and the strengthened three-factor check \texttt{three.c}
printed
\begin{verbatim}
checked=1624999999 max_trials=7 first_at=4116065275
checked=1624999999 max_trials=18 first_at=8380232611
\end{verbatim}
The second line proves the final sentence of Theorem~\ref{thm:ap}, and either line covers $N\le1.3\cdot10^{10}$ for the
first.

\emph{Middle range: the interval recursion.} For a half-open interval of length $x$ let $S$ be the number of survivors
(integers in the interval hitting no class at the sieving primes) and $V=\prod(1-2/p)$ over the sieving primes. Let $U(x)$
and $D(x)$ be upper bounds for $S/x-V$ and $V-S/x$ respectively, uniformly over intervals and classes. Initially both are
$1/x$. Appending a prime $p$ gives valid bounds
\begin{gather*}
 V'=V(1-2/p),\qquad U'(x)=U(x)+(2/p)D(x/p),\\
 D'(x)=\min\big(V',D(x)+(2/p)U(x/p)\big).
\end{gather*}
Indeed subtract the counts in the two new classes: each class is a progression, giving an interval of length $x/p$ with two
forbidden classes at each old prime, by invertibility. The cap follows from nonnegativity. This works in any class to a
modulus coprime to the list. We use the interval with endpoints $-1/2$ and $X-1/2$, neither an integer.

Write $q=101/100$. For $i=1100,1120,\dots,8020$ put $e=i+20$ and cover $q^i\le X\le q^e$. Sieve by the primes up to, but
excluding, the first prime $z>q^{\min(900,140+\lfloor i/10\rfloor)}$. Put
\[
 b=\min\big(\lfloor0.7i\rfloor,\lfloor0.8i\rfloor-300\big),\qquad A=2e+70,\qquad W=5b-A,\qquad j_0=\lfloor\log_qz\rfloor .
\]
Then $\log_qm<A$, since $q^{70}>2$. Store the bounds at thresholds $x\ge q^k$, starting from $q^{-k}$. For
$h=1+\lfloor\log_qp\rfloor$ use the old index $k-h$ for the smaller length; when it is negative, use the trivial
lower-error bound $V$ and upper-error bound $1+pq^{-k}$. Hence $G=V-D_i$ bounds $S/X$ from below, and for a prime in the bin
$[q^j,q^{j+1})$ above the sieving limit a single class costs at most $H_j/p$ in units of $X$, where $H_j=V+U_{i-j-1}$.

A bad survivor, with $\Omega(m)\ge5$, has total weight at least $W$ from primes in $[z,q^b)$, using the weight
$b-\log_qp$ with multiplicity; the omitted larger terms are nonpositive. Charge $b-j$ for a distinct prime divisor in bin
$j$. If $p^2\mid N$, replace the charge by $W$ for the single class. For $p\nmid N$ and $p^2\mid m$, raise the charge to at
least $W$. This covers all repetitions. The following upper bounds for the total charge divided by $X$ implement these
rules.
\begin{enumerate}
\item Allow two classes per prime, costing $\sum_{j=j_0}^{b-1}C_j\sum_{q^j\le p<q^{j+1}}2/p$, where $C_j=(b-j)H_j$.
Including the whole first bin only increases this. Use the explicit primes below the bin $J=\lfloor\log_q100000\rfloor$,
and for the bins from $J$ on use
\[
 \sum_{j=J}^{b-1}\big(2C_j/j+0.002(C_j-C_{j-1})_+\big),
\]
with predecessor $0$ at the start. Indeed \eqref{a:1} bounds the mass on each run of bins by the sum of $2/j$ plus $0.002$,
since $q^J>95000$; integrate over the heights of the coefficients, the integral of the number of runs above a height being
the sum of the positive increases. This applies also to the upward-rounded coefficients.
\item Add $\lfloor(e+70)/j_0\rfloor\max_{j_0\le j<b}(W-2(b-j))_+H_jq^{-j}$. This covers the possible excess for $p^2\mid N$,
since the square of the product of such distinct primes divides $N$, and $\sqrt N<q^{e+70}$.
\item For primes from $z$ through $P=100000$ with $2h\le i$, add $2(W-(b-h))_+(V+U_{i-2h})/p^2$ for the two possible lifts;
replacing $h-1$ by $h$ only increases the allowance. For the remaining primes add $2W(1/(P-1)+q^{b-i})$, plus $2W/(p_0-1)$ if
a first prime $p_0\le P$ failed the test. This uses the unsieved estimate $2W(1/p^2+1/X)$, integral comparison for the
reciprocal squares and the fact that there are fewer than $q^b$ relevant primes.
\end{enumerate}
With $T$ the sum of the allowances, the test is $W>0$, $G>0$ and $A/b+T/(bG)<5$, that is $T<WG$. All arrays in
\texttt{prior.py} are scaled by $10^{32}$; powers of $q$ are enclosed by outward rounding, the bins are checked on both sides,
inverse powers are bounded above, $V$ is enclosed, and $U,D$ are upper bounds computed by the displayed recursion, with
upper divisions rounded up. The output gives the maximum of $A/b+T/(bG)$, rounded up in units of $10^{-4}$, with the
attaining block, prime and exponent:
\begin{verbatim}
R = 5 blocks = 347 max = (49914, 8020, 7753, 5614)
\end{verbatim}
Thus all $347$ blocks pass, with maximum $4.9914<5$. The endpoint checks are $4q^{2200}<1.3\cdot10^{10}$ and
$8040\log q>79.75$.

\subsection{A scale for primes}\label{ssec:scale}
For the rest of the proof put $c=0.9125$. For each prefix of the odd primes define
\[
 V=\prod(1-2/p),\qquad w=c/\sqrt V .
\]
Write $w_0(p),w_1(p)$ for the values before and after a prime $p$ is appended. Its segment $(w_0,w_1]$ has mass
\[
 \lambda_p=\int_{w_0}^{w_1}\frac{2\,du}u=-\log(1-g_p),\qquad g_p=2/p .
\]
Thus $g_p\le\lambda_p\le g_p/(1-g_p)$, and $\lambda_p/g_p\le1+1/(p-2)$ by the logarithm series. We need
\begin{equation}\label{a:2}
 \log p\le w_0(p)\quad(p\ge7),\qquad(\log3-w_0(3))_++(\log5-w_0(5))_+<0.22,
\end{equation}
and also $\log p\ge d\,w_1(p)$ in each row of the following table.
\[
\begin{array}{ccc}
 \text{minimum }w_1&d&\text{additional lower bound on }p\\\hline
 5.4&0.970&199\\
 10&0.997&199\\
 11&0.999&59000
\end{array}
\]
The program \texttt{prep.py} checks these for primes up to $100000$. Above this,
\[
 w_1(p)=\frac{cM(p)}{2\sqrt{C(p)}},\qquad C(p)=\prod_{3\le r\le p,\ r\text{ prime}}\big(1-(r-1)^{-2}\big),
\]
and likewise with left limits for $w_0$. The product $C(p)$ through $p<100000$ lies in the interval
$[0.660162345,\,0.660162346]$, and the tail
multiplies it by at least $0.99998$, by summing reciprocal squares over integers. Using the estimate of
Section~\ref{ssec:local} together with $1.78107<e^\gamma<1.78108$, one obtains \eqref{a:2} and the table by substitution, as checked in
\texttt{prep.py}. In particular the segments extend to infinity.

The certifications in \texttt{prep.py} are elementary. Products are rounded outward at scale $10^{30}$ and integer square
roots are used. After extracting a power of two, $\log((1+t)/(1-t))=2\sum_{i\text{ odd}}t^i/i$ is summed through $i=79$
with $0\le t\le1/3$; the tail is at most $2(1/3)^{81}/(1-1/9)$. In fixed point the input loses less than one unit, each odd
power loses at most the previous error divided by $9$ plus $3$ units by multiplication, and division loses less than one
further unit per term. An allowance of $10^6$ units covers all errors, including the multiple of $\log2$. For $n=10^6$,
integral comparison gives $H_n-\log n-1/n\le\gamma\le H_n-\log n$, each scaled harmonic term losing less than one unit; the
logarithm computed by the exact fraction series and then floored loses less than two units (in the upper comparison the
harmonic sum has at least two exact terms); the program allows two units for it in the lower comparison for $\gamma$
and in the upper enclosure of $\log100$. Exponentials use terms through $100$, giving lower bounds for nonnegative
arguments; at arguments up to $1$ the tail is at most $2/101!$, covered by the slack in the upper comparisons.

\subsection{Smooth counting and a square majorant}
Let $K_x$ be the density of the sum of $12$ independent uniform random variables on $[-x/12,x/12]$. We use the count
$\sum_{k\in\Z}K_x(k-b)f(k)$ with an arbitrary centre $b$. Restricting to a class modulo $d$ replaces $x$ by $x/d$, changes
the centre and multiplies the count by $1/d$, by scaling. In the application $x=X$ and $b=-1/2$, so $|2k+1|<2X$ wherever the
weight is positive, and either sign of $2k+1$ gives a permissible positive odd integer by taking absolute values.

\begin{lemma}\label{lem:smooth}
Let $P(k)$ be a finite sum of exponentials $e(k\theta)$ with rational frequencies of reduced denominators at most $D$, and
let $\E_0$ denote the average over a common period. If $D^2\le x/6$, then
\begin{equation}\label{a:3}
 \sum_kK_x(k-b)|P(k)|^2\le(1+0.000005)\,\E_0|P|^2 .
\end{equation}
\end{lemma}

\begin{proof}
The Fourier transform of the density is $(\sin(\pi xt/6)/(\pi xt/6))^{12}$, by integrating the uniform density and
multiplying. For a frequency difference $\alpha$, the sum of the twisted samples $\sum_kK_x(k-b)e(\alpha k)$ is a sum over
$t\in\Z-\alpha$ of these transforms times unimodular phases, by periodising $K_x(u-b)e(\alpha u)$ with period one and
evaluating at zero. (Integration over a period gives the indicated Fourier coefficients, which are absolutely summable; a
continuous periodic function with zero coefficients vanishes, since its convolutions with the Fej\'er kernels
$n^{-1}|\sum_{j=0}^{n-1}e(jt)|^2$ vanish and tend uniformly to the function, the kernels having integral one and tending
uniformly to zero away from the integers.) Combine equal frequencies modulo $1$. In a fixed row of the expanded square the
frequency differences, including all integer translates, have spacing at least $1/D^2$, by cross multiplication. The term at
zero gives the diagonal. All others have absolute row sum at most $2\sum_{n\ge1}(\pi n)^{-12}<0.000005$, using $\pi>3$ and
integral comparison. Then $2|ab|\le|a|^2+|b|^2$ and orthogonality over the period give \eqref{a:3}.
\end{proof}

The same calculation on a single progression of step $d$ bounds the relative error from the density $1/d$ by
$2.2(2d/x)^{12}$. Another bound for that progression is $1/d+6/x$, obtained by conditioning on $11$ of the uniforms and
counting in an interval of length $x/6$.

\emph{A probabilistic parametrisation.} Take any prefix of the odd primes, optionally omitting one prime other than $3$ and
$5$. Keep the full scale $w$, and write $V_*$ for the product over the active primes. Let $I_p(k)$ be the indicator of a hit
at $p$. Under $\E_0$ the indicators are independent with probabilities $g_p$, by the Chinese remainder theorem. Separately
form a random set $D'$ by independent inclusions with probabilities $g_p$ over the full prefix; extra randomness is allowed.
Given a nonnegative random variable $h$ with positive mean, vanishing unless the product of the active primes in $D'$ is at
most $\sqrt{x/6}$, put
\[
 P(k)=\frac{\E\big[h\prod_{p\in D'\ \mathrm{active}}(1-I_p(k)/g_p)\big]}{\E h}.
\]
Its frequencies satisfy the condition of \eqref{a:3}, since each term is periodic modulo the corresponding product. It
equals $1$ at no hit, and at a single active hit $r$ it equals
\begin{equation}\label{a:4}
 1-\frac{\E[h\mid r\in D']}{\E h}.
\end{equation}
Moreover
\begin{equation}\label{a:5}
 \E_0P^2\le V_*\frac{\E h^2}{(\E h)^2}.
\end{equation}
In fact the products for distinct active subsets are orthogonal, by their zero-mean factors. The squared norm for a subset
$S$ is $\prod_{p\in S}(1-g_p)/g_p$, and the probability of $S$ is $V_*$ divided by this norm. Squaring the coefficients
gives \eqref{a:5} by the conditional mean-square inequality. Dummy randomness, including any omitted prime, causes no
difficulty.

\subsection{A finite distribution that works at every scale}
The following construction supplies $h$ and makes all computations independent of the number of large primes. Use a grid of
size $1/B$ and bounds $L\le w\le H'$, where $H'=0$ in the code denotes an unbounded upper endpoint. The variable $J$ is a
nonnegative integer.

On a segment of labels $t=u/w$ place random points with intensity $2\,dt/t$. Precisely, on disjoint pieces use independent
Poisson counts whose means are the masses, with points independently distributed according to the normalised mass on each
piece; it suffices to split at the finitely many prime and grid boundaries. A count of mean $a$ has probabilities
$e^{-a}a^n/n!$, and sums over disjoint pieces are Poisson with the summed means, by multiplying generating functions.
Include a prime when its segment contains a point. The resulting probabilities are exactly $1-e^{-\lambda_p}=g_p$.
\begin{itemize}
\item \emph{Finite upper endpoint.} Handle the first $24$ odd primes, through $97$, by independent Bernoulli choices, or the
whole prefix if it is shorter. Each selected prime adds $\lceil B\ell_p/L\rceil$ to $J$, where $\ell_p$ is the upper bound
for its logarithm in \texttt{initial.txt}. For a short prefix set $q=B$; otherwise set $q=\lfloor B\underline w_0(101)/H'\rfloor$
using the tabulated lower bound $\underline w_0(101)$. Use points on $(q/B,1]$ for the remaining primes, retaining extra
points before their segments as dummy points. Each point in $((j-1)/B,j/B]$ adds $j$ to $J$. By \eqref{a:2} the logarithm of
the selected product is at most $wJ/B$.
\item \emph{Infinite upper endpoint.} Use $q=1$, with the same grid points above $1/B$ for all primes, including dummy points
as needed. On the parts of the prime segments below $1/B$ use independent points with the same intensity, without adding them
to $J$, and write $U$ for the sum of $Bt$ over these points. Only labels above $c/w>0$ are needed. Discard the event $U>20$
by setting $h=0$ there. Its probability is below $10^{-13}$: conditioning on the Poisson counts and using their exponential
series,
\[
 \E e^{2U}\le\exp\Big(2\int_0^1(e^{2t}-1)\frac{dt}t\Big),\qquad\int_0^1(e^{2t}-1)\frac{dt}t=\sum_{n\ge1}\frac{2^n}{n!\,n}\le2+1+\frac{e^2-5}3<4,
\]
so the probability is below $e^{-32}<10^{-13}$. On the retained event the logarithm of the product is at most
$w(J+20)/B+0.22$, by \eqref{a:2}. The event is independent of $J$.
\end{itemize}

For a lower threshold $s\le\log x/w$, truncate $h$ to $J\le i$, with
\begin{equation}\label{a:6}
 i=\Big\lfloor\frac B2\Big(s-\frac{1.80}L\Big)\Big\rfloor\qquad\text{or}\qquad i=\Big\lfloor\frac B2\Big(s-\frac{2.24}L\Big)\Big\rfloor-20
\end{equation}
in the finite and infinite cases respectively; the program rounds the subtracted fraction upward first. The support
condition of \eqref{a:5} follows, since $\log6<1.80$.

\emph{Certifying the law.} The function \texttt{Law} in \texttt{large.cpp} uses the scale $10^{18}$ for probabilities,
$H_0=10^{14}$ for logarithms, $R=10^9$ for $L,H'$ and $Q=10^{12}$ for the final quantities; all arrays have index at most
$4B$. For the point part alone the generating function is
\[
 (q/B)^2\exp\Big(\sum_{j=q+1}^B2\log\frac j{j-1}\,z^j\Big),
\]
and differentiation gives the recurrence
\[
 kP_k=\sum_{j=q+1}^{\min(k,B)}2j\log\frac j{j-1}\,P_{k-j}\qquad(k\ge1),
\]
where $P_k$ is a probability and the constant coefficient is $(q/B)^2$. The code encloses the multiplier via
$4j\sum_{n\text{ odd}}(2j-1)^{-n}/n$ through $n=39$. Before multiplication by $4j$, $50$ units of $1/H_0$ cover the $20$ floored
powers and divisions (the iterated power floors are exact floors of the scaled powers), and the omitted tail is less than one
unit, since $2j-1\ge3$. Then each Bernoulli convolution is applied in descending index order; all increments are
nonnegative, so no term beyond the array can affect an entry. The arrays \texttt{low} and \texttt{high} use floors and
ceilings throughout, and their total difference in probability units is checked to be at most $10^{-7}$.

For an index $i$, let $C_i,M_i,U_i$ denote the stored values in real units: the zeroth, first and second moments of $J/B$ on
$J\le i$ for the lower masses, rounded down, down and up respectively to $1/Q$. If $h$ is the truncation indicator,
\eqref{a:3}--\eqref{a:6} bound the smooth no-hit count divided by $V_*$ by $1.00001/C_i$, allowing also for the discarded
event.

\subsection{Lower bounds for zero and one hit}
For full prefixes containing $3$ and $5$, still allowing one omission other than these, let $E_+$ and $E_-$ be the positive
parts of the relative excess and deficit of the smooth no-hit count compared with $V_*$, uniformly over the classes and the
centre. The parameter is $s=\log x/w$.

If $F(r)$ bounds the opposite error at all earlier stages with parameter at least $r$, then for $s\ge3.2$,
\begin{equation}\label{a:7}
 E_\pm\le10^{-10}e^{-(s-3.2)}+s^{-2}\int_s^\infty2tF(t-1)\,dt .
\end{equation}
To see this, start immediately after $5$. By the progression bound after Lemma~\ref{lem:smooth}, the initial error in final
units is at most $(w/w_1(5))^2\cdot2.2(30e^{-ws})^{12}$, since the survivors there form a union of classes modulo $15$. This
decreases in $w\ge w_1(5)>2$ and is bounded by the first term of \eqref{a:7}, using $e^{6.4}>600$. Telescope the changes of the
unnormalised error at fixed $x$. At a new active prime subtract the counts in its two classes, using scale $x/p$ in each; the
change for an upper bound uses a lower bound there, and conversely. The coefficient of the opposite relative error, after
dividing by the final product, is at most
\[
 w^2(2/p)/w_0(p)^2=s^{-2}\int_{\log x/w_1(p)}^{\log x/w_0(p)}2t\,dt .
\]
Omitting a prime can only decrease the ratio of the earlier to the final product, and its own step is skipped. Throughout each
integration segment $\log(x/p)/w_0(p)\ge t-1$, by \eqref{a:2}. These segments are disjoint up to endpoints. This proves
\eqref{a:7}, and shows that its right side evaluated at a threshold is valid for every larger parameter.

First, $E_-\le\min(1,e^{8-s})$, and $E_+\le e^{8-s}$ for $s\ge7$. The trivial deficit bound is $1$. Induct on the length of
the prefix, using \eqref{a:7} for the upper error from $7$ and for the lower error from $8$, with $F(t-1)=e^{9-t}$. After
division by $e^{8-s}$ the integral contributes $2e(s+1)/s^2<0.89$, and the initial term suffices by itself at the first stage.

The procedure \texttt{tables} in \texttt{large.cpp} refines this as follows. All entries are bounds at thresholds
$s\ge i/T$, $T=1000$. For $3200\le i\le6000$, first make an upper-error cap, the maximum of $1.00001/C_{i'}-1$ with $i'$ the
index in \eqref{a:6}, over the following cases.
\begin{itemize}
\item Prefixes of lengths $2$ through $23$, with their tabulated scale endpoints and $B=600$.
\item From the lower endpoint for length $24$, successive blocks $[L,\lfloor1.06LR\rfloor/R]$, the next start being the
previous end, while $L<300$, with $B=1100$.
\item For $w\ge300$, the infinite case with $B=9000$.
\end{itemize}
Initialise the deficit table \texttt{D} by the exponential bound, using $(1+1/T)^{-1}\ge e^{-1/T}$ and upward rounding. The
transform applied to an opposite table $F$ in real units is
\[
 10^{-10}+\frac{10^{-6}T^2+\sum_{j=i}^{30T-1}(2j+1)F_{j-T}}{i^2}.
\]
This uses the left threshold on each cell in \eqref{a:7} and the original exponential bound for the tail,
$\int_{30}^\infty2te^{9-t}\,dt=62e^{-21}<10^{-6}$. In $30$ passes, set \texttt{A} to the transform of \texttt{D} from index
$3200$, taking the minimum with the cap where available, and decrease \texttt{D} by taking its minimum with the transform of
\texttt{A} from index $4200$. Each pass uses established bounds; there is no limiting argument. Selected entries of the output,
in units of $10^{-12}$, are
\begin{verbatim}
s*1000=3200 U=1625844797821 D=1000000000000
s*1000=5249 U=330094362628 D=315278460757
s*1000=6249 U=77393982204 D=79678225437
s*1000=7249 U=12826265723 D=12763420909
\end{verbatim}

\subsection{The main weighted inequality}\label{sec:largerange}
Assume $\log X\ge79.75$. Put $v=7.25$, $v_0=7.2498$ and $y=5.175$. Take the shortest prefix with scale $w\ge\log X/v$; thus
$w\ge11$. The last prime of the prefix is at least $59000$, so by the ratio of scales and $7.25\sqrt{1-2/59000}>7.2498$,
\[
 v_0w\le\log X\le vw .
\]
Use the full prefix, with product $V=(c/w)^2$, and smooth weights at $X$ and $-1/2$. Divide all smooth counts in this section by
$V$. Fix a block $L\le w\le H'$, or $w\ge L$, as in the function \texttt{score}. Write
\[
 m_0=2v+0.7/L,\qquad Y=e^{yw},\qquad W_0=5-m_0/y,\qquad W_r=4-(m_0-\log r/w)/y .
\]
Then $\log m/w<m_0$.

Give each integer $k$ a weight $b(k)$ equal to $1$ if it has no hit, $a_r^2$ if it has exactly one hit, at the prime $r$, and
zero otherwise, where
\begin{equation}\label{a:8}
 A(t)=t(0.58+0.08t-0.12t^2),\qquad a_r=\big(A(w_0(r)/w)-1/(r-2)-6/Q\big)_+
\end{equation}
when $w_1(r)\ge5.4$ and $w_0(r)/w\ge1/B$, and $a_r=0$ otherwise. The function $A$ is increasing on $[0,1]$ and at most $0.6t$
there, by differentiation. We have $0<W_0<2.2$ and $0<W_r<1.4$ on this range.

Call the primes beyond the prefix and below $Y$ \emph{charge primes}. If every candidate is bad, the following inequality
holds after excluding the integers with a repeated factor at their single hit or at a charge prime:
\begin{equation}\label{a:9}
 b(k)\begin{cases}W_0&\text{no hit},\\W_r&\text{one hit at }r,\\0&\text{otherwise}\end{cases}
 \ \le\ b(k)\sum_{p\text{ charge},\ p\mid m}\Big(1-\frac{\log p}{yw}\Big).
\end{equation}
Indeed the sum over all prime factors with multiplicity is $\Omega(m)-\log m/(yw)$; the omitted larger terms are
nonpositive, and at most one factor from the prefix has to be subtracted, even for a padded hit. We bound the right side over
all integers from above, and the left side from below allowing for the exclusions.

\subsubsection{The left side before exclusions}
The no-hit contribution is at least $W_0(1-D_{\lfloor Tv_0\rfloor})$. At a single hit $r$, require survival at every other
prime and apply the previous subsection with $r$ omitted, in each of its two classes. This gives the lower bound
\[
 a_r^2W_r\frac{g_r}{1-g_r}\big(1-D_{\lfloor T(v_0-\log r/w)\rfloor}\big).
\]
A different valid deficit bound may be used at each label. In particular $g_r/(1-g_r)\ge\lambda_r$, and on the segment of the
prime in the variable $t=u/w$ we have $\log r/w\le t$. Thus we may integrate pointwise lower bounds against the mass
$2\,dt/t$, even when the segment crosses grid boundaries; equivalently, each pointwise bound for the coefficient of the mass
holds for the full single-prime count divided by $\lambda_r$.

For the cell $[j/B,(j+1)/B]$ inside $[0,1]$ use only $j\ge\max(2,\lceil5.4B/L\rceil)$. Let $t,t_1$ be the lower endpoint
rounded down and the upper endpoint rounded up, in units $1/Q$. Throughout the cell $w_1(r)\ge5.4$, by the exact endpoint
test. Use $d=0.997$ if $tL\ge10$ after downward rounding and $d=0.970$ otherwise, and the lower bound $p_*\ge199$ for $r$
given by the maximum of $199$ and the rounded-down exponential of $d\min(20,tL)$ (the program \texttt{ex} sums through $60$
terms with downward rounding, capping at $10^8$). By Section~\ref{ssec:scale}, $\log r/w\ge dt$. Also
\[
 w_0(r)/w\ge t\sqrt{1-2/r}\ge t\big(1-1/(p_*-1)\big),
\]
which ensures the grid condition of \eqref{a:8}, using the exact left endpoint. Use this lower argument in $A$, subtract
$1/(p_*-2)+10/Q$, and take the positive part to bound $a_r$ from below; the function \texttt{shape} rounds down, with error
below $3/Q$ at a fixed grid argument. The remaining factors are bounded below by
\[
 4-(m_0-dt)/y,\qquad1-D_{\lfloor T(v_0-t_1)\rfloor}.
\]
The mass of the cell is at least $2/(j+1)$. These are the terms summed in \texttt{single}.

\subsubsection{A joint upper bound for the right side}
For each charge prime $p$, each of its at most two classes gives a smooth sum with scale $x=X/p$ and multiplier $1/p$. Use its
segment in the same coordinate $t=u/w$, now above $1$. On the whole segment
\[
 0.999t\le\log p/w\le t .
\]
In the cell with endpoints $t,t_1$ rounded as above, take $s=v_0-t_1$ in \eqref{a:6}. We bound the smooth sum of $b$ at this
smaller scale by $V$ times a number $K_i$ depending on the index $i$ in \eqref{a:6}, uniformly for every such class.

Set $C=C_i$, $M=M_i$ and $\mu=\lfloor QM/C\rfloor/Q$. Use the random variable
\begin{equation}\label{a:10}
 h=\one_{J\le i}\big[1+\kappa(\mu-J/B)\big],
\end{equation}
also zero on the discarded event of the previous subsection. Here $\kappa$ is a real slope (called \texttt{k} in
\texttt{score}). Choose $0\le\kappa\le1$ with $\kappa(i/B-\mu)\le1$; this makes \eqref{a:10} nonnegative and nonincreasing in
$J$. The code checks these conditions, $C\ge0.1$ and $\mu<3$.

For every integer $1\le j\le\min(i,B)$ let $A_j$ be the downward evaluation of $A(j/B)$ in \texttt{ar}. Choose the slope so that
\begin{equation}\label{a:11}
 C_{i-j}+10^{-6}-\kappa\big[M_{i-j}+(\lfloor Qj/B\rfloor/Q-\mu)C_{i-j}\big]\le(1-A_j)C .
\end{equation}
The bracket is \texttt{den} in units of $1/Q^2$, and the excess at slope zero is \texttt{num} in those units. The program
checks that the denominators are nonnegative, ignores nonpositive excesses, and otherwise takes the maximum of the required
slopes, rounding the numerator up and the denominator down before an upward division. For $j>i$ a shift by $j$ kills
\eqref{a:10}.

The following error details connect \eqref{a:11} with \eqref{a:4}. Temporarily ignore the discarded event and write $h_0(J)$
for \eqref{a:10}. The true mean is at least $C-6/Q$. Indeed on the lower masses the total is between $C$ and $C+1/Q$, the first
moment between $M$ and $M+1/Q$, and $0\le M-\mu C\le C/Q$; additional masses contribute nonnegatively. The true expectation of
$h_0(J+j)$ is at most the left side of \eqref{a:11} minus $5\cdot10^{-7}$: the coefficient of the mass is at most $4$, the first
moment enters with a nonpositive sign, and the extra probability beyond the lower masses is at most $10^{-7}$; the rounding of
the mass adds at most $4/Q$. Consequently
\begin{equation}\label{a:12}
 \E h_0(J+j)\le(1-A_j)\,\E h_0(J).
\end{equation}

For an eligible single hit $r$, all points in its segment belong to the point part of the law: $r\ge199$, and in the unbounded
case its segment starts at or above $1/B$. Let $j=\lceil Bw_0(r)/w\rceil$; each such point adds at least $j$. The indicator of
inclusion is bounded by the number of points in the segment. For a Poisson count $Z$ of mean $a$,
$\E[Zf(Z)]=a\E f(Z+1)$, by shifting the series. Apply this on the separate pieces of the segment, conditioning on all other
counts. Monotonicity, independence of the discarded event and \eqref{a:12} give
\[
 \frac{\E[h\mid r\in D']}{\E h}\le\frac{\lambda_r}{g_r}(1-A_j).
\]
Since $0\le A(j/B)-A_j\le5/Q$ by the rounding rules and $0<A'(t)<1$, the quantity \eqref{a:4} is at least $a_r$ whenever
$a_r>0$. At no hit it is $1$. Hence $P^2\ge b$ everywhere. This is why the two types of integers can share one upper bound.

For the numerator in \eqref{a:5}, expanding the square on the lower masses gives
\[
 \E h^2\le C+\kappa^2(U_i-\mu^2C)+4\cdot10^{-6}.
\]
In detail, the linear cross term is at most $6/Q$, since $\mu C\le M$; in the quadratic term the rounding of the total mass
adds at most $9/Q$; and the extra probability contributes at most $16\cdot10^{-7}$. The discarded event only decreases the
numerator. For the denominator, $\E h\ge(1-10^{-13})(C-6/Q)$. Thus a valid cost, including \eqref{a:3}, is
\begin{equation}\label{a:13}
 K_i=1.00001\,\frac{C+\kappa^2(U_i-\mu^2C)+4\cdot10^{-6}}{C^2}.
\end{equation}
The program rounds this up, checking that the rounded variance term is nonnegative. All computed costs are at most $8$.

Use $g_p\le\lambda_p$ and integrate the cost over the segments of the charge primes. The upper bound for the charge is
\begin{equation}\label{a:14}
 \sum_{j\ge B,\ 0.999j/B<y}\frac2j\big(1-0.999t/y\big)K_{i(v_0-t_1)} ,
\end{equation}
with $t,t_1$ again the rounded endpoints of the cell. For every label in the segment of a charge prime the corresponding cell
bounds the contribution of the entire prime per unit of $g_p$. Thus splitting segments and including extra nonnegative terms
are valid, and $2/j$ bounds the mass of the cell from above.

\subsubsection{The cost of the exclusions}
We show that a deduction of $0.37/L$ from the computed lower bound suffices. The four estimates below bound the loss
multiplied by $w$. We have $w\ge11$ and $\sum_{p^2\mid N}\log p\le\log(2X)<7.32w$. For single hits of positive weight,
$W_ra_r^2\le0.54(\log r/w)^2$, by Section~\ref{ssec:scale} and \eqref{a:8}.
\begin{enumerate}
\item If $r^2\mid N$, use only the artificial class for this single hit. There is one actual class, and the two classes gave
identical lower allowances, so we need deduct only half of the allowance of that prime. Before multiplication by $w$ this is
at most $W_ra_r^2/(r-2)$, since the original allowance was at most $W_ra_r^2g_r/(1-g_r)$. The loss times $w$ is at most
$0.54\cdot7.32\cdot5.3/197$, using $r\ge199$, $\log199<5.3$ and the decrease of $\log r/(r-2)$.
\item For $r\nmid N$, a repeated hit specifies at most two classes modulo $r^2$. Require survival with $r$ omitted. Since
$\log r\le w$, the parameter is at least $v_0-2>5.249$. The table of the previous subsection bounds the count in final units
by $2(1+0.5)/(r^2(1-2/r))<3.1/r^2$. Thus the loss times $w$ is at most
$\frac{0.54\cdot3.1}{11}\cdot\frac{5.3^2+2\cdot5.3+2}{198}$, using the integral of $(\log t)^2/t^2$ from $198$. If $r\mid N$
but $r^2\nmid N$, no repetition is possible.
\item A repeated charge prime $p\mid N$ requires $p^2\mid N$. There are at most seven such primes, since $p\ge e^{0.999w}$.
For the single class use the bound $8/p$ for the weighted count from \eqref{a:13}--\eqref{a:14}, valid on every relevant
segment, and multiply by at most $2.2$ for the left side of \eqref{a:9}. The loss times $w$ is at most
$2.2\cdot8\cdot7\cdot11/59000$, by the decrease of $we^{-0.999w}$ and $e^{10.989}>59000$.
\item For repeated charge primes $p\nmid N$, disregard the hit conditions and use $b\le1$. Each of the two classes costs at
most $1/p^2+6/X$ before division by $V$. Summing over integers from $e^{0.999w}$ for the squares, and using that there are
fewer than $Y$ primes for the errors, bounds the loss times $w$ by
\[
 \frac{4.4w^3}{c^2}\Big(\frac1{e^{0.999w}-1}+6e^{-2.07w}\Big)\le\frac{4.4\cdot11^3}{c^2}\Big(\frac1{58999}+6e^{-2.07\cdot11}\Big),
\]
both terms decreasing, by differentiation.
\end{enumerate}
The four bounds, rounded up in millionths by \texttt{prep.py}, are $106345$, $31275$, $22970$ and $119218$, with sum below
$370000$. This proves the deduction. No assumption of squarefreeness outside the indicated ranges is needed.

\subsubsection{The final certificate}
The loop calling \texttt{score} uses consecutive blocks starting from $L=11$, replacing $L$ by $H'=\lfloor1.02LR\rfloor/R$ until
reaching or passing $400$, with $B=1300,2000,3000$ for starts below $40$, from $40$ to below $100$, and from $100$
respectively. One final block uses $L=400$, $H'=0$, $B=14000$ and covers all $w\ge400$. The first and last rows of
\texttt{large.out} are
{\footnotesize\begin{verbatim}
L H B base singleton charge loss margin
11000000000 11220000000 1300 2157872838882 304951913193 2415799753987 33636363637 13388634451
400000000000 0 14000 2169678922347 414621504823 2580739918886 925000000 2635508284
minimum 2635508284
\end{verbatim}}
The first two columns have scale $10^9$ and the last five scale $10^{12}$. The program takes the lower bound for the base plus
the lower bound for the singleton contribution, minus the upper bounds for the charge and the loss. The minimum over the
$183$ blocks is $0.002635508284>0$. This contradicts \eqref{a:9} summed against the smooth weights, so some candidate has
$\Omega(m)\le4$. Together with Section~\ref{ssec:middle} this proves Theorem~\ref{thm:ap}, since the ranges overlap:
$[11,1.3\cdot10^{10}]$, then $4(1.01)^{2200}\le N\le4(1.01)^{16080}$ with $4(1.01)^{2200}<1.3\cdot10^{10}$, then
$\log X\ge79.75$ with $8040\log(1.01)>80>79.75$. \qed

\begin{remark}[Three factors]\label{rem:three}
Replacing the bad threshold $5$ by $4$, the direct check succeeds through $1.3\cdot10^{10}$, but in the last unbounded block the
base alone falls by more than $0.98$ while the margin before losses is below $0.004$. There is a stronger obstruction to
retuning. Keep the form of \eqref{a:9}, the lower table above, and the procedure of bounding each progression on the right by
a majorant square and replacing $g_p$ by the segment mass; allow arbitrary cutoffs $v=\log X/w>0$, $y>1$ and arbitrary
nonnegative weights for no hit and for individual single hits. Put $f(v)=\max_{0\le i\le\lfloor1000v\rfloor}(1-D_i)$ for
$v<6.4$ and $f(v)=1$ for $v\ge6.4$, and let $B_*$ be the average of the weight under the independent hit law divided by $V$;
for weights $1$ and $a_r^2$ it is $1+\sum_ra_r^2g_r/(1-g_r)$. With threshold $4$ the left allowance before losses is at most
$B_*f(v)(4-2v/y)_+$. A nonnegative majorant square on the right has independent average at least $VB_*$, and every label
$1<t<y$ lies on a charge-prime segment, so the upper allowance is at least $B_*\int_1^y(1-t/y)\,2\,dt/t=B_*(2\log y-2+2/y)$.
A strict victory would need $4f(v)>2\log y-2+2(1+vf(v))/y\ge2\log(1+vf(v))$, the second inequality by minimising in $y$. In
fact $\exp(2f(v))\le1+vf(v)$ everywhere: for $v\ge6.4$ use $e^2<7.4$, and below this the function \texttt{barrier} checks the
left endpoint of each grid cell, where $f$ is constant, bounding the exponential by its series through order $24$ rounded up
termwise plus $10^{-12}$ for the tail. It prints \texttt{three-factor test: minimum positive-f gap 2107184273}. This compares
the allowances used in the proof, not the actual counts; it says only that this method, with these tables, cannot give three
factors.
\end{remark}

\subsection{Lean formalisation of the logical skeleton}\label{sec:lean}
The file \texttt{lean/\allowbreak LeanProofs/\allowbreak EulerAlmostPrime.lean} (Lean~4 with Mathlib; Appendix~\ref{app:comp}) proves a conditional
implication. Its main theorem \texttt{euler\_four} has three hypotheses: \texttt{DirectCheck}, which is the four-factor
statement itself for $11\le N\le1.3\cdot10^{10}$ and is verified by the program \texttt{three.c}, not by Lean; the
existence of a \texttt{MiddleCertificate} for each eligible $N\equiv3\pmod8$ in each of the $347$ blocks; and the
existence of a \texttt{LargeCertificate} for each eligible $N$ with $\log X\ge79.75$. The certificates are structures
whose fields are the inequalities that the programs certify (for a middle block, a survivor lower bound $GX$ and a
charge upper bound $TX$ with $T<(5-\theta)G$; Lean normalises the charge by $b\log q$, so its $\Lambda$ is $b\log q$, its
$\theta$ is $A/b$ and its charge bound is $T_{\mathrm{Lean}}=T_{\mathrm{paper}}/b$, and the test $T_{\mathrm{Lean}}<(5-\theta)G$
is the test $T_{\mathrm{paper}}<WG$ of \texttt{prior.py} divided by $b$; for the large range, the smooth weighted inequality, proved above with Lemma~\ref{lem:smooth}, the Poisson
law, the error tables, \texttt{prep.py}, \texttt{large.cpp} and \cite[Lemma~A.1]{DJ25}). They are not instantiated from the
program outputs. From these hypotheses Lean derives the four-factor statement of Theorem~\ref{thm:ap} for all $N\ge11$.
Without hypotheses the file proves the local facts of Section~\ref{ssec:local} ($m\equiv1\pmod4$; at most two classes
$k\bmod p$ with $p\mid N-(2k+1)^2$, at most one if $p\mid N$), the identity
$\sum_{p^v\parallel m}v(1-\log p/\Lambda)=\Omega(m)-\log m/\Lambda$, the pointwise inequality \eqref{a:9} and its unweighted
form used in Section~\ref{ssec:middle}, the passage from each certificate to a candidate with $\Omega(m)\le4$, and the
covering of all $N\ge11$ by the three ranges ($347$ blocks, $4q^{2200}<1.3\cdot10^{10}$ and $e^{80}<q^{8040}$). The
certificates are stated in terms of Lean-defined objects (the candidates, $m=(N-a^2)/2$ and its factorisation), so the step
from the certified inequalities to $\Omega(m)\le4$ is checked, not assumed. The computations, the Fourier estimate
\eqref{a:3}, the Poisson law, the error tables, the interval recursion and the Mertens bounds are not formalised, and the
three-factor finite statement is not in Lean.
\appendix
\section{Computations and how to reproduce them}\label{app:comp}

The programs, their outputs and the Lean files are in the folder \href{https://github.com/jvvk/mathematics/tree/euler-square-plus-twice-prime-v1/euler-square-plus-twice-prime}{\texttt{euler-\allowbreak square-\allowbreak plus-\allowbreak twice-\allowbreak prime}} of \texttt{github.com/jvvk/mathematics} (tag \texttt{euler-\allowbreak square-\allowbreak plus-\allowbreak twice-\allowbreak prime-\allowbreak v1}).
The proofs of Theorems~\ref{thm:uncond}--\ref{thm:grh} use no computation beyond the finite exact checks listed in
\ref{app:r3}; the floating-point runs in \ref{app:r3c} are diagnostics only. The proof of Theorem~\ref{thm:ap} depends on the
four programs of \ref{app:r5}: \texttt{three.c}, \texttt{prior.py}, \texttt{prep.py} and \texttt{large.cpp}. Folder names
below refer to the reproduction package: \texttt{verify/r3}, \texttt{verify/r3c}, \texttt{verify/r5ap}, the Lean folder
\texttt{lean/} (\texttt{LeanProofs/\allowbreak EulerAlmostPrime.lean} and its mutation suite \texttt{scripts/\allowbreak mutants.toml}) and \texttt{verify/extra}. The
script \texttt{verify/reproduce.sh} runs the commands below, and only these: the programs of \texttt{verify/r3},
\texttt{verify/r3c} and \texttt{verify/r5ap}. It does not run the programs in \texttt{verify/extra} or the Lean file. Each
Python script it runs asserts the results stated below for it and exits with an error on a discrepancy, and the outputs
of the programs for Theorem~\ref{thm:ap} are compared byte for byte with the stored ones. The commands stop at the first
failure; each compilation is on its own line, because \texttt{set -e} does not apply to the left side of \texttt{\&\&}.
\texttt{prep.py} regenerates \texttt{initial.txt}, which \texttt{large.cpp} reads, before \texttt{large.cpp} is built.
{\footnotesize
\begin{verbatim}
set -eo pipefail
cd verify/r3
for f in small checks characters triangle; do python3 -B $f.py; done
cd ../r3c
for f in small explicit experiment additive check_more; do python3 -B $f.py; done
cd ../r5ap
clang -O3 -ftrapv check.c -o check
./check | cmp - direct.out
clang -O3 -ftrapv three.c -o three
./three | cmp - three.out
python3 -B prior.py | cmp - prior.out
python3 -B prep.py | cmp - prep.out          # also writes initial.txt
clang++ -O3 -std=c++17 -ftrapv -fsanitize=undefined \
  -fno-sanitize-recover=all large.cpp -o large
./large | cmp - large.out
\end{verbatim}}
The programs below were rerun by an independent checker with identical output, except where a section says the checker
used its own program instead.

\subsection{\texorpdfstring{Programs for Theorems~\ref{thm:uncond} and~\ref{thm:78}}{Programs for Theorems 1 and 2}}\label{app:r3}
Folder \texttt{verify/r3}.
\begin{itemize}
\item \texttt{small.py}: sieves to $10^6$ and counts, for each $N\equiv3\pmod8$, all positive odd $a\le\sqrt N$ with
$(N-a^2)/2$ prime. Output: the only exception up to $10^6$ is $N=3$; there are $7080832$ representations of the
$125000$ targets up to $10^6$.
\item \texttt{checks.py}: exact checks of the $2$-adic fibres of Section~\ref{sec:local} (property~1) through $8192$, the
principal local sums for squarefree moduli $q\le150$ (nonsquarefree moduli have $\mu(q)=0$ and are skipped), and the
exponent bookkeeping of Sections~\ref{sec:zeros} and~\ref{sec:78} at the endpoints of each band. Output:
\begin{verbatim}
2-adic fibers OK through 8192
principal local sums OK through 150 (before mu, even q has minus at 2)
saving 100/399 exception exponent 299/399 U lower 75151/95000
minimum mean square savings by endpoint tests
79/100 47/100 0 9/40 63/250
79/100 47/100 9/40 7/20 2627/9000
79/100 47/100 7/20 1/2 2627/9000
1 9/20 1/5 9/40 23/50
1 9/20 9/40 7/20 9/20
1 9/20 7/20 1/2 9/20
repulsion plus density 199/200
\end{verbatim}
The script also asserts $4.22/5>0.79$.
\item \texttt{characters.py}: a floating-point comparison of \eqref{eq:4} with the direct Fourier coefficient for the
character of order four modulo $5$ with $\psi(2)=i$ and its lifts to $5s$, $1\le s\le40$: $4100$ comparisons passed at
tolerance $10^{-10}$.
\item \texttt{triangle.py}: the rational check of the small-first-zero inequality of Section~\ref{sec:common} (row
$A=3.99$), with $e^{-x}$ enclosed by Taylor sums of degrees $79$ and $80$. Output:
\begin{verbatim}
L 399/100 cost < 291/1000 margin > 59/200
\end{verbatim}
\end{itemize}
The independent checker's own programs are in \texttt{verify/extra/alt-r3}. They tested \eqref{eq:4} for every primitive
character of conductor in $\{1,3,4,5,7,8,9,12,15,16,20,21,25,27,28,35,36,45\}$ with the selected cofactors
$s\in\{1,2,3,4,5,6,7,9,10,11,14,15\}$ and modulus $rs\le230$ (\texttt{local.py}: $77493$ comparisons, maximum error
$1.8\cdot10^{-12}$), the uniform approximation of Lemma~\ref{lem:uniform} numerically (\texttt{t1.py}: in four test
cases the sampled maximum of $|T-T^*|/(X/\sqrt P)$, over a finite grid of $\alpha$, lay between $2.50$ and $3.75$), and the inequality of the table in Section~\ref{sec:common} in $40$-digit arithmetic on a grid of
$20000$ points (\texttt{tri.py}: minimum normalised margin $0.0575$). The table value $t_0=2.55$ has little slack: the
argument fails at $2.53$.

\subsection{\texorpdfstring{Programs for Theorem~\ref{thm:grh}}{Programs for Theorem 3}}\label{app:r3c}
Folder \texttt{verify/r3c}. These are floating-point experiments and certify nothing.
\begin{itemize}
\item \texttt{small.py} (\texttt{small.out}): sieve to $10^6$; the only exception is $N=3$, and the mean number of
representations beyond $3$ is $1.75$, $3.98$, $9.11$, $22.17$, $56.65$ at $10^2,\dots,10^6$.
\item \texttt{explicit.py} (\texttt{explicit.out}): compares \eqref{g:4} with the direct sum for $\zeta$ and for the
character modulo $4$ at $M=512$; including the line integral reduces the discrepancy from about $1.8$ and $0.77$ to at most
$2\cdot10^{-8}$.
\item \texttt{experiment.py} (\texttt{experiment.out}): trapezoidal estimates of \eqref{g:7} and \eqref{g:1} divided by
$Mh\ell^2$ and $qMh\ell^2$ at $M=16384$, all below $0.08$; the two descriptions of $A_q(m)$ agree for $q\le48$ ($1176$
comparisons, maximum difference $1.30\cdot10^{-15}$); and the normalised terms of \eqref{g:10}--\eqref{g:14} for
$M=1024,4096,16384$.
\item \texttt{additive.py} (\texttt{additive.out}): \eqref{g:1} at $M=512$ for all $32768$ grid radii and
$q\in\{3,5,6,9,10,15,21\}$; maxima of the normalised estimate between $0.038$ and $0.087$.
\item \texttt{check\_more.py} (\texttt{more.out}): \eqref{g:8} at $M=4096$, $q\le25$ ($1200$ tests, largest discrepancy
$2.41\cdot10^{-14}$), and the singular series against $J_N(0)/L(1,\chi_N)$ computed independently.
\end{itemize}
The independent check of this section, by direct summation and quadrature without the FFT, found the largest normalised
value of the left side of \eqref{g:1} to be $0.94$ (at $M=2$, $q=2$), against the constant $10^{26}$, and no exception
other than $N=3$ below $2\cdot10^7$. Its programs are not part of the reproduction package.

\subsection{\texorpdfstring{Programs for Theorem~\ref{thm:ap}}{Programs for Theorem 4}}\label{app:r5}
Folder \texttt{verify/r5ap}, run with assertions enabled by the commands above. The four-factor direct check
\texttt{check.c} (output \texttt{direct.out}) is implied by \texttt{three.c}. The proof programs use no floating-point
operations. \texttt{large.cpp} uses signed $128$-bit intermediates and checked division; costs are rounded upward and
left-side allowances downward. The outputs are
\begin{verbatim}
three.out:  checked=1624999999 max_trials=18 first_at=8380232611
direct.out: checked=1624999999 max_trials=7 first_at=4116065275
prior.out:  R = 5 blocks = 347 max = (49914, 8020, 7753, 5614)
prep.out:   C bounds in 1e-9: 660162345 660162346
            elementary comparisons passed
            loss terms rounded up in millionths: 106345 31275 22970 119218
large.out:  183 blocks, minimum 2635508284
\end{verbatim}
Independent reruns: a separate checker based on a smallest-prime-factor sieve (\texttt{mine.c})
reproduced both direct counts and records over the whole range; \texttt{prior.py} and \texttt{prep.py} reran byte for byte;
\texttt{large.cpp}, rebuilt with undefined-behaviour, address and signed-overflow sanitisers, produced byte-identical output;
and a float64 reimplementation of the law, the error tables and the final weighted inequality of Section~\ref{sec:ap}
(\texttt{indep.py}), written from the text and not from \texttt{large.cpp}, reproduced the tables to
seven or eight digits and the margins $0.013388676$, $0.010987334$ and $0.002635588$ for three blocks, each slightly above
the certified value, as outward rounding requires. The finite part (A.1) of \cite[Lemma~A.1]{DJ25} was recomputed over all
of $[2,4\cdot10^9]$ (\texttt{mertens.c}, in long double arithmetic, so a check and not a certificate), with minimum
absolute margins $1.0\cdot10^{-5}$ and $1.4\cdot10^{-5}$ for the two inequalities and $\pi(4\cdot10^9)=189961812$. The
programs \texttt{mine.c} and \texttt{indep.py} are in \texttt{verify/\allowbreak extra/\allowbreak alt-r5ap}, and
\texttt{mertens.c} is in \texttt{verify/\allowbreak extra/\allowbreak mertens}.

The search to $N\le10^{11}$ is \texttt{check.cpp} in \texttt{verify/\allowbreak extra/\allowbreak search-1e11}, with its output \texttt{check.txt}: it covers
$1\le n\le1.25\cdot10^{10}$, $N=8n+3$, so it excludes $N=3$ and reaches $N=10^{11}+3$. Every tested target
$11\le N\le10^{11}+3$ is $a^2+2p$, $N=3$ being the known exception, and the largest least admissible $a$ in that
range is $1809$, at $N=56290789699$. An independent program, not part of the reproduction package, reproduced the
record list. The search is evidence only and is used in no proof.

\paragraph{Data and code.} The programs and outputs listed above accompany this preprint, together with the Lean file
of Section~\ref{sec:lean}.

\section*{Acknowledgement and use of AI}
The author used AI tools in this work. OpenAI's Codex (GPT-6.3-Astra) found the proofs of Theorems~\ref{thm:uncond}--\ref{thm:ap}
and wrote the certificate programs. Anthropic's Claude Fable checked the proofs of Theorems~\ref{thm:uncond}, \ref{thm:grh}
and~\ref{thm:ap} independently and reran the computations. Anthropic's Claude (Opus~5.5) checked the citations against the
sources, wrote the Lean formalisation and drafted the text. The author is responsible for the content.

\end{document}